\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor,tikz,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Gaussian primes and Liouville cancellation on short families of horizontal lines},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}

\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\OO}{\mathcal O}
\newcommand{\NN}{\mathrm N}

\newcommand{\ra}{\mathfrak a}

\newcommand{\rd}{\mathfrak d}
\newcommand{\rp}{\mathfrak p}

\newcommand{\EE}{\mathbb E}
\newcommand{\cM}{\mathcal M}
\newcommand{\cP}{\mathcal P}
\newcommand{\cD}{\mathcal D}
\newcommand{\cL}{\mathcal L}

\newcommand{\cE}{\mathcal E}

\newcommand{\cJ}{\mathcal J}
\newcommand{\cW}{\mathcal W}

\newcommand{\C}{\mathbb C}
\newcommand{\e}{\mathrm e}
\newcommand{\mug}{\mu_{\Q(i)}}
\newcommand{\vg}{\Lambda_{\Q(i)}}
\newcommand{\sigs}{\mathfrak S}

\newcommand{\vp}{\varphi}

\newcommand{\plus}{\log^+}
\newcommand{\coord}{\mathop{\rm Im}}
\newcommand{\lcm}{\operatorname{lcm}}

\newcommand{\st}{\mathop{\sum}\nolimits^{*}}
\begin{document}
\begin{center}
{\LARGE\bfseries Gaussian primes and Liouville cancellation\\[3pt]
on short families of horizontal lines\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $N<n\le 2N$ and $1\le m\le H\le N$. For $H\ge N^{0.383}$
we give an asymptotic formula for the number of primes
$n^2+m^2$ on almost every line of fixed $m$. We sum the
absolute errors over $m$, allowing a separate subinterval
in $n$ on each line. For the von Mangoldt function the
sum of the errors is $O_A(NH(\log N)^{-A})$ for each $A>0$.
The same bound holds for the absolute sums of the Liouville
and M\"obius functions on these values. For the two signs we
obtain cancellation on average down to $H=N^{1/3-o(1)}$.
Both estimates extend to quadratics of discriminant $-4m^2$
with small positive leading coefficient. The line $m=1$
remains open.

The proof separates short periodic weights in $m$.
Their contribution involves angular Hecke characters.
We apply the two van der Corput operations on the Gaussian
lattice to real parts of holomorphic phases. This also gives
a prime number theorem in annular sectors of area at least
$X^{0.692}$ at norm $X$. For the remaining weights,
two Gaussian factors of comparable norm lead to a congruence
between two row indices. We count the pairs giving each
multiplier in this congruence and apply a fourth moment
of Dirichlet character sums.
\end{abstract}
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.2em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\section{How many lines are needed?}\label{sec:results}
Fix $m\ge1$ and let $n$ run from $N$ to $2N$. Two questions
about the polynomial $n^2+m^2$ are how often it is prime and how
often it has an even number of prime factors, counted with
multiplicity. Both are open already for $m=1$. Each full range of
$n$ corresponds to a horizontal segment in the Gaussian integers.
We ask how short a family of adjacent segments suffices for
an asymptotic formula on almost all of them.

For example, let $H=\lfloor N^{0.383}\rfloor$. For all but
$O_B(H(\log N)^{-B})$ integers $1\le m\le H$, for every fixed $B>0$,
we obtain
\begin{align*}
 \#\{N<n\le2N:n^2+m^2\ \text{prime}\}
     &\sim \sigs(m)\frac{N}{2\log N},\\
 \#\{N<n\le2N:\lambda(n^2+m^2)=1\}
     &\sim \frac N2 .
\end{align*}
Here $\lambda(n)=(-1)^{\Omega(n)}$ is the Liouville function.
The local factor for primes is
\begin{equation}\label{eq:series}
 \sigs(m)=\frac4\pi
 \prod_p \frac{1-(1+\chi(p))/p}{(1-1/p)(1-\chi(p)/p)}
 \prod_{p\mid m}\left(1+\frac{\chi(p)}{p-1-\chi(p)}\right),
 \qquad \chi=\chi_{-4}.
\end{equation}
The first product converges absolutely and is positive.
For instance $\sigs(3)/\sigs(1)=2/3$, whereas
$\sigs(5)/\sigs(1)=4/3$. Indeed, divisibility of $m$ by an odd
prime replaces either zero or two forbidden classes of $n$ by one.

\subsect{Absolute errors on individual lines}
Write $L=\log(2N)$. All maxima below run over real intervals
$I\subset[N,2N]$, with $|I|$ denoting length. Let
\[
  \cE_m(N)=\max_I\left|\sum_{n\in I}\Lambda(n^2+m^2)-|I|\sigs(m)\right|,
 \qquad B_m(N)=\max_I\left|\sum_{n\in I}P(n,m) f(n^2+m^2)\right|.
\]
For $B_m$ take any of $f=\lambda,\mu$ and
$P(n,m)=1,\ind_{(n,m)=1}$. Here $\mu$ is the M\"obius function.
We shall use the two exponents
\begin{equation}\label{eq:exps}
        \beta=\frac{344}{1115},\qquad
        \alpha=1-2\beta=\frac{427}{1115}<0.383.
\end{equation}

\begin{thm}\label{th:lines}
For fixed $\delta,A>0$ and $N^{\alpha+\delta}\le H\le N$,
\begin{equation}\label{eq:full}
     \sum_{m\le H}\big(\cE_m(N)+B_m(N)\big)
                          \ll_{A,\delta} NH L^{-A}.
\end{equation}
The same holds if $\Lambda$ is replaced by the function
supported on primes with value $\log p$ at $p$.
\end{thm}

For prime powers of exponent at least two the total contribution
in the rectangle is $O(N L^3)$. Indeed there are $O(NL)$ such
powers up to $5N^2$, with $O(L)$ representations each by Gaussian
factorization. Also $\sigs(m)\gg 1/L$ for $m\le N$ by Mertens'
theorem. The two examples at the start follow from
\eqref{eq:full} by Markov's inequality and
$\log(n^2+m^2)=2\log N+O(1)$ in the range considered.

\subsect{A shorter family for signs}
A separate argument allows a small error on every line
before summing. Put $x_+=\max(x,0)$ and $\plus y=(\log y)_+$.

\begin{thm}\label{th:cube}
For each $A>0$ there is $C_A>0$ such that for $1\le H\le N$,
\begin{equation}\label{eq:cube}
 \sum_{m\le H}
 \left(B_m(N)-C_A N\frac{\log L+\plus(N/H^3)}{L}\right)_+
                   \ll_A NH L^{-A}.
\end{equation}
Here and throughout the paper $N$ is sufficiently large.
\end{thm}

In particular the sum of the $B_m(N)$ is $o(NH)$ whenever
$\plus(N/H^3)=o(\log N)$. The bound for the mean is
$O_D(N(\log L)/L)$ for $H\ge N^{1/3}L^{-D}$ with any fixed $D>0$.
The subtraction in \eqref{eq:cube} can be as large as a constant
times $N$ for $H=N^{1/3-\delta}$ with fixed $\delta>0$.
For primes, the points responsible for this subtraction
include the prime values themselves.

\begin{cor}\label{cor:same}
Outside a set of positive integers $m$ with finite reciprocal sum,
for every fixed $D>0$ we have
\[
   \sup_{2m\le N\le m^3(\log m)^D} B_m(N)/N
                         \ll_D \frac{\log\log(3m)}{\log(3m)} .
\]
On the same set of remaining integers, for any fixed $A,\delta>0$
and $2m\le N\le m^{1/\alpha-\delta}$ we have
$\cE_m(N)+B_m(N)\ll_{A,\delta} N L^{-A}$.
\end{cor}

\begin{proof}
Take $M<m\le 2M$ dyadically, $H=2M$ and dyadic bases $N_0\ge 2M$
covering the required ranges. Each $[N,2N]$ meets at most two
successive dyadic intervals apart from endpoints, which can be
assigned to one of them. There are $O_D(\log M)$ bases in the
first range, with $\plus(N_0/H^3)\ll_D\log L$.
Theorem~\ref{th:cube} with precision $6$ leaves $O_D(M L^{-5})$
exceptions per base. In the second range take $\delta'>0$ small
with $(\alpha+\delta')(1/\alpha-\delta)<1$ when the range is
nonempty. We have $H\ge N_0^{\alpha+\delta'}$ for large $M$.
Use Theorem~\ref{th:lines} with precision $A+6$. The reciprocal
sums converge after summing over the bases and $M$. For a single
exceptional set take integer $D,A$ and $\delta=1/j$ for positive
integers $j$, include the four choices in $B_m$, and retain from
the $i$th exceptional set a tail of reciprocal sum $\le2^{-i}$.
\end{proof}

\subsect{A family of quadratic polynomials}
The two theorems extend to an arbitrary small leading
coefficient. For positive integral $a$ and $t\in\Z$ put
\[
  \cM_{a,t}=\{1\le m\le H:a\mid t^2+m^2\},\qquad
  F_m(j)=aj^2+2tj+(t^2+m^2)/a,\qquad m\in\cM_{a,t}.
\]
Thus $aF_m(j)=(aj+t)^2+m^2$. Every integral quadratic with
positive leading coefficient and discriminant the negative
of a nonzero square has this shape. Indeed a discriminant
is $0$ or $1$ modulo four, so both the square root of its
negative and the linear coefficient are even. Define
\begin{equation}\label{eq:seriesq}
  \sigs_{a,t}(m)=\frac4\pi\prod_p
       \frac{1-\rho_m(p)/p}{(1-1/p)(1-\chi(p)/p)},\quad
  \rho_m(p)=\#\{j\bmod p:F_m(j)\equiv0\bmod p\}.
\end{equation}
Except at $p\mid a$ the factors are the same as in
\eqref{eq:series}, so the product converges absolutely
and can be zero.

\begin{thm}\label{th:quad}
Let $B>0$ be fixed and $1\le a\le L^B$. Define
\[
 \cE_{a,t,m}=\max_I\left|\sum_{aj+t\in I}\Lambda(F_m(j))
                              -\frac{|I|}{a}\sigs_{a,t}(m)\right|,
 \qquad
 B_{a,t,m}=\max_I\left|\sum_{aj+t\in I} f(F_m(j))\right|
\]
for $f=\lambda$ or $\mu$. For every fixed $A,\delta>0$ we have
\begin{equation}\label{eq:quad}
  \sum_{m\in\cM_{a,t}}\big(\cE_{a,t,m}+B_{a,t,m}\big)
       \ll_{A,B,\delta} NH L^{-A}\qquad(N^{\alpha+\delta}\le H\le N).
\end{equation}
One can also keep just the primes with their logarithms.
For $1\le H\le N$ there is $C_{A,B}$ such that
\begin{equation}\label{eq:quadsieve}
 \sum_{m\in\cM_{a,t}}\left(B_{a,t,m}-C_{A,B}\frac Na
                     \frac{\log L+\plus(N/H^3)}{L}\right)_+
                   \ll_{A,B} NH L^{-A}.
\end{equation}
Both estimates are uniform in $a,t$.
\end{thm}

For instance $a=2,t=1$ selects odd $m$ and the polynomial
$2j^2+2j+(1+m^2)/2$. Its values are odd since $m^2\equiv1\bmod8$.
The factor at $2$ in \eqref{eq:seriesq} is two and cancels
the denominator $a$ in the main term. In general, if there
is any admissible residue class of $m$ and $H\ge 2a$,
there are $\gg H/a$ such lines. Powers of $a$ in the error
bounds can be absorbed by increasing $A$. We prove the
extension in Section~\ref{sec:quad}.

\subsect{A consequence for the angular distribution of primes}
In $\OO=\Z[i]$ write $\NN z=z\bar z$ for the norm.
The following theorem describes a different region in the same
plane. Associate elements are counted separately.

\begin{thm}\label{th:sectors}
Let $0<Y\le X$ and let $I$ be an arc of angular length
$0<|I|\le\pi/2$, in radians. Suppose $Y|I|\ge X^{1-\beta+\delta}$
for some fixed $\delta>0$. For $A>0$,
\begin{equation}\label{eq:sectors}
 \sum_{\substack{z\in\OO,\ X<\NN z\le X+Y\\ \arg z\in I}}
          \Lambda(\NN z)=\frac{2|I|Y}{\pi}
                       + O_{A,\delta}\big(|I|Y(\log X)^{-A}\big).
\end{equation}
For $f=\lambda,\mu$, the analogous sum with summand
$f(\NN z)$ is $O_{A,\delta}(|I|Y(\log X)^{-A})$, also when
restricted to $z$ with coprime coordinates.
\end{thm}

The exponent $1-\beta$ is $771/1115<0.692$.
Rotation is allowed, and the same bounds hold for the norm
interval $(X-Y,X]$ under the same conditions.
The relation $\alpha=1-2\beta$ in \eqref{eq:exps} has a geometric
explanation. When $X=N^2$ the rectangle has area $NH$ and lies at
angles of order at most $H/N$. The number of angular modes we
need to resolve that scale is of order $N/H$ up to small powers.
To separate the lines one also needs an estimate with an
arbitrary bounded weight on $m$.

\section{Two estimates for the same strip}\label{sec:route}

\subsect{Earlier results}
Fouvry and Iwaniec \cite[Theorem 1]{FoI} allow arbitrary
complex weights of modulus at most one on one coordinate of
the Gaussian primes of norm at most $X$. Their error
$O_A(X(\log X)^{-A})$ is on the scale of the full disc.
See also Friedlander and Iwaniec \cite{FrI} for restrictions
on both coordinates. Merikoski \cite[Theorem 1.3]{Mer}
studies an asymptotic with weights of total absolute mass
at least $X^{2/5+\eps}$ on a sparse set of ordinates at
scale $\sqrt X$, subject to a bound on concentration on
multiples. His Remark 7.1 discusses small angles near an axis.
The determinant in
\cite[Section 6.1]{Mer} and the large sieve for roots of
$-1$ in \cite[Lemma 2.11]{Mer} are especially relevant below.
We take a whole interval adjoining the axis, of length as small
as $X^{0.1915}$ with $X=N^2$. The weight on this interval may
select the sign of the error on each line. We use the numbering
of the cited arXiv versions throughout. Theorem 1.3, Remarks
1.5 and 7.1, and Lemmas 2.11 and 2.12 of \cite{Mer} correspond
to Theorem 1.6, Remarks 1.8 and 7.7, and Lemmas 2.12 and 2.13
in the journal. We discuss the normalization of the main term
in Section~\ref{sec:constants}.

Grimmelt, Merikoski, Pandey and Pascadi
\cite[Theorems 1.1--1.3]{GMPP} treat primes and the M\"obius
function on $n^2+h$ with $h$ ranging over consecutive integers.
For another average over the constant term see \cite{PoulyTr}.
In a range $1\le h\le H^2$, even an exceptional set of size
$O_A(H^2(\log H)^{-A})$ may contain all the squares.
Here the variable $m$ is the square root of the constant term.
For a fixed irreducible quadratic, the question of lower bounds
for both signs, as in \cite{Pouly2026Quad}, is distinct from
the asymptotic formula sought on a single line.

For related questions about signs in sectors see Ku\'s
\cite{Kus} and Burgin and Giannitsi \cite{BG}. The latter
explain the connection with parity on the line $m=1$
around \cite[(5.2)]{BG}. An inert prime ideal contributes
one prime factor to an ideal and two to its rational norm.
The distinction disappears on $m=1$. Here we count rational
prime factors of the norm, including at nonprimitive points
where the distinction matters.

For annular sectors, Stucky \cite[Theorem 1.1]{Stu}
gives an asymptotic when the product of angular length and
length in norm is at least $X^{7/10+\delta}$ for the power
lengths in that theorem. He also discusses Ricci's estimate
for full sectors and reports Heath-Brown's objection to an
earlier argument by Maknys claiming the exponent $11/16$.
Our exponent lies between $11/16$ and $7/10$.
See \cite{HL} for the existence problem in narrow sectors,
\cite{HLR} for almost all directions, and \cite{JT} for
almost primes in almost all narrow sectors. We work uniformly
in direction. The comparison with Stucky in
Theorem~\ref{th:sectors} concerns the exponent in an asymptotic
formula. We use both angular and radial frequencies, as in
\cite{Stu}, and give a direct pair count for the class of
coefficients that occurs in our proof.

Chandler \cite[Theorem B]{Chandler} gives an argument for a
count of order $\sqrt X$ for primes $X<p\le2X$ expressible
as $n^2+m^2$ with $1\le m\ll\log p$. His argument uses the
recent manuscripts \cite{OAIERH,OAI386} of OpenAI, including
higher symmetric powers beyond the scope of the accompanying
Lean formalization of the elliptic Riemann hypothesis. This
count combines the lines before estimating the error. Our
proof requires neither of those manuscripts.

\subsect{Where a line weight enters}
By duality we can test the error against any $|a_m|\le1$.
On each of a logarithmic number of blocks we project $a_m$
onto the span of the additive characters of small denominator.
Write $a_m=p_m+b_m$ for the two parts. The following two sums
illustrate the different inputs, with $\coord z$ denoting the
imaginary part of $z$:
\[
    \sum_{n,m}p_m\vg((n+im)),\qquad
    \sum_{z,w}\alpha_z\gamma_w b_{\coord(zw)}.
\]
We write $(z)$ for the ideal generated by $z$ and $\vg$ for
the von Mangoldt function on ideals. Norm restrictions and
smooth weights are suppressed here.

For $p_m$ the main estimate is a mean over Hecke characters,
Theorem~\ref{th:mean}. It gives the local density in
\eqref{eq:series}. For $b_m$ we expand the arithmetic function
by a convolution identity. In the second sum suppose that
$\NN z\asymp R$ and $\NN w\asymp N^2/R$. After Cauchy--Schwarz
in $w$ the determinant
\[
 d=|\coord(\overline{z_1}z_2)|\ll RH/N
\]
links two ordinates $m_1,m_2$ through $m_2\equiv c m_1\bmod d$
when the two $z_j$ are primitive. An additive large sieve
suffices for $d$ much smaller than $H$. For $R=N$ the largest
determinants have size $H$ and this estimate loses its saving.
We count the pairs giving each unit $c$ by counting bases of
an integer lattice. This allows us to keep a mean over $c$,
and a multiplicative large sieve then applies to the square
of a character sum. The length of that square is of order $H^2$,
just the square of the largest modulus.

\subsect{Where the exponents enter}
For the projected weight write $K$ for a bound on the product of
the angular and radial frequency ranges. In a product of four
smooth sums of lengths about $X^{1/4}$, we estimate two in mean
square and two pointwise. With lengths $P_1\le\cdots\le P_4<K$
and product $X$, the normalized cost up to $X^\eps$ is
\begin{equation}\label{eq:guide}
   \frac{K^{1+4\kappa}}{\sqrt X}
                     (P_1P_2)^{\lambda_0-\kappa-1/2}.
\end{equation}
Here $(\kappa,\lambda_0)$ is a pair of exponents for a sum
over $\Z[i]$. Since $\lambda_0-\kappa\ge1/2$ for the pairs
we use, the largest cost occurs for four equal lengths.
The pair $(1/6,2/3)$ gives $K<X^{3/10}$ with a fixed power
margin. Iterating two operations on holomorphic phases gives
the larger exponent $\beta$ of \eqref{eq:exps}. We prove the
operations in Section~\ref{sec:process}. The phase for the
first application is the real part of a multiple of $\log z$.

For example, set $K=X^{0.306}$. With two lengths
$X^{1/2}$ we can use the bound $K/X^{1/2}$ on one factor
and Cauchy--Schwarz on the other at cost $\sqrt K$. This gives
$X^{-0.041}$ before small losses. With four equal lengths,
\eqref{eq:guide} for $(1/6,2/3)$ gives $X^{0.010}$, losing
the saving. The last pair in Section~\ref{sec:four} gives
an exponent below $-0.003$ in the same expression. This
example explains the need for the iteration. The shorter
factors with M\"obius coefficients require a separate argument.

For Theorem~\ref{th:cube}, we first extract a divisor made
of small primes. In the projected part this divisor lets us use
a bound with a logarithmic loss on the other variables.
In the remainder it can be placed on either side of the
bilinear sum. This flexibility is needed for three factors
of norm close to $N^{2/3}$ when $H$ is close to $N^{1/3}$.

\subsect{Conventions}
The norm of a nonzero integral ideal $\ra$ is $\NN\ra$.
We write $\tau_j$ for the number of ordered factorizations
into $j$ integral ideals or $j$ positive integers as appropriate,
and $\tau=\tau_2$. We use $\e(x)=\exp(2\pi i x)$.
All smooth cutoffs have compact support unless otherwise
specified. A sum of length $P$ on ideals is supported on
$\NN\ra\asymp P$, with $P\ge1$. Constants in comparisons of
lengths and the number of factors in a convolution are fixed.
The letter $C$ in logarithmic losses denotes a fixed exponent
that may change. Choices involving these exponents will be
made in order. All implied constants may depend on fixed
parameters. Some are ineffective because of the use of
Siegel's theorem.

\section{Two van der Corput operations in the plane}\label{sec:process}

Let $\mathcal P$ be the set obtained from $(0,1)$ by finitely
many applications of
\[
  A(\kappa,\lambda_0)=
    \left(\frac{\kappa}{2+2\kappa},
                  \frac{\kappa+\lambda_0+1}{2+2\kappa}\right),
   \qquad
  B(\kappa,\lambda_0)=(\lambda_0-1/2,\kappa+1/2).
\]
We apply a word from right to left. These are the classical
rules of the method of exponent pairs \cite{GK}.
For $\mathcal P$ one has $0\le\kappa\le1/2\le\lambda_0\le1$.
Our application uses a two-dimensional sum with both
coordinates differenced. The Hessian of $\Re f$ for a holomorphic
function $f$ has determinant $-|f''|^2$. This identity makes
the choice of a differencing direction particularly simple.

\begin{lem}\label{lem:ab}
Fix $(\kappa,\lambda_0)\in\mathcal P$ and a point
$z_0\in\C\setminus\{0\}$. In a neighbourhood of $z_0$ let
\[
 f_0(z)=c z^\mu\quad(\mu<1,\ \mu\ne0),\qquad
          \text{or}\qquad f_0(z)=c\log z
\]
with a fixed local branch, real $\mu$, and $c\in\C^\times$.
There are concentric discs $D\Subset D'$ about $z_0$ and
$\eta>0$ with the following property. Let $f$ be holomorphic
on $D'$ with $\sup_{D'}|f-f_0|<\eta$, up to an additive constant.
For $W\in C^\infty_c(D)$, $T\ge Z\ge1$, and $a,b\in\C$,
\begin{equation}\label{eq:ab}
 \left|\frac{1}{Z^2}\sum_{n\in a+\Z[i]}W(n/Z)
     \e\big(T\Re f(n/Z)+\Re(bn)\big)\right|
    \ll (T/Z)^{2\kappa} Z^{2\lambda_0-2}.
\end{equation}
The constant is uniform in $a,b$. It is bounded by a fixed
multiple of a $C^j$ norm of $W$ for some fixed $j$. We may
fix the outer disc $D'$ at the outset with closure in any
prescribed neighbourhood of $z_0$ on which the branch exists.
For $c$ in a compact subset of $\C^\times$ the choices may be
made uniform.
\end{lem}

\begin{proof}
We induct on the word, simultaneously for all the reference
phases in the lemma. Use $\mu=0$ for the logarithm.
At the start $(0,1)$ suffices by counting points.
Work inside the prescribed $D'$. Once proved for a single
reference, the assertion applies to all sufficiently close
coefficients $c$ with half the tolerance, on the same pair
of discs. Use a finite subcover and the smallest of the
support discs and tolerances for a compact set of coefficients.
On smaller discs in $D'$ the proximity assumption controls
derivatives by Cauchy's formula. We arrange that
$|f'|$ and $|f''|$ are bounded above and below by positive
constants. We can also make $f'$ injective on an enlarged
support disc by imposing
\[
             |f''(z)-f_0''(z_0)|<|f_0''(z_0)|/4
\]
there and integrating along segments. All discs can have
closures in the region of the chosen branch.

\subsect{Small heights without modulation}
Denote the normalized sum on the left of \eqref{eq:ab} by
$\Sigma(T,Z)$, before absolute values. We will need, for $b=0$,
\begin{equation}\label{eq:smallheight}
 |\Sigma(S,Z)|\ll
 \begin{cases}
     S^{-4},&1\le S\le c_1 Z,\\
     Z^{-1},&c_1 Z\le S\le Z,
 \end{cases}
\end{equation}
where $c_1>0$ is small and fixed. By Poisson summation the
integrals have phase $\Re(S f(z)-Z m z)$, $m\in\Z[i]$.
Identifying the dual lattice this way conjugates the usual
dual variable. The translation $a$ introduces a factor of
modulus one. In the first range the gradient has size $\gg S$
for $m=0$ and $\gg Z|m|$ for $m\ne0$. Integration by parts
gives the first bound. In the second range only boundedly many
indices require stationary phase. The Hessian is nonsingular,
so each integral is $O(Z^{-1})$. The other indices are summable
by parts.

\subsect{The $B$ operation}
Put $Y=T/Z\ge1$. With the linear modulation restored,
Poisson summation gives integrals
\[
   I(u)=\int_{\C} W(z)\e\big(T\Re(f(z)-u z)\big)\,\dd z,
           \qquad u=(m-b)/Y,\quad m\in\Z[i],
\]
where $\dd z$ is area measure. The multipliers from $a$ are
constant times $\e(\Re(am))$, hence are admissible linear
modulations in \eqref{eq:ab}. Let $z(u)$ be the local inverse
of $f'$ and put
\[
     f^*(u)=f(z(u))-u z(u),\qquad (f^*)'(u)=-z(u).
\]
For the reference power the inverse is
$(u/(c\mu))^{1/(\mu-1)}$ in the appropriate branch.
Thus the reference for $f^*$ has exponent $\mu/(\mu-1)<1$,
and for the logarithm it is $-c\log u$ up to a constant.
These calculations also show that all new coefficients are
nonzero.

Here is the choice of neighbourhoods. Apply the induction
hypothesis at $u_0=f_0'(z_0)\ne0$ for this new reference.
Prescribe there an outer neighbourhood with closure in
the image under $f_0'$ of an injectivity disc compactly
contained in $D'$. On the closure of that outer neighbourhood
the inverse exists for
all sufficiently close perturbations and converges uniformly
to the reference inverse as the perturbation tends to zero.
This follows by applying Rouch\'e's theorem on the boundary of
the original neighbourhood to $f'(z)-u$. Shrink the support
disc at $z_0$ so that its image lies inside the new support
disc with a fixed margin. Consequently the induction hypothesis
applies to $f^*$ and the new amplitude below. Only finitely
many such choices are needed for compact ranges of reference
coefficients, by taking a finite cover.

For uniformity we give the stationary phase calculation
in this case, cf.\ \cite[Theorem 7.7.5]{Horm}. Write
$z_*=z(u)$. In a small disc about $z_*$ change variables to
\[
  w=(z-z_*)\left(\frac{2(f(z)-f(z_*)-u(z-z_*))}
                                  {(z-z_*)^2}\right)^{1/2}.
\]
The quotient extends holomorphically with value $f''(z_*)$.
The new variable is a holomorphic coordinate on a disc of
uniform radius, by the derivative bounds and the lower bound
on $|f''|$. Its area Jacobian at the centre is $|f''(z_*)|$.
Use a smooth cutoff there and integrate by parts away from
this disc. After removing the critical value the phase is
$T\Re(w^2)/2$. For the Fourier transform with kernel
$\e(-x\cdot\xi)$, the two Fresnel integrals give the multiplier
\[
         T^{-1}\e\big(-(\xi_1^2-\xi_2^2)/(2T)\big).
\]
Indeed one can insert $\exp(-\pi\delta|w|^2)$ and let
$\delta$ decrease to zero after Fourier inversion of the
amplitude. The Gaussian multipliers have modulus at most
$T^{-1}$ and the limiting constant phases cancel. Replacing
the exponential by one costs $O(T^{-2})$ after integration,
using the bounded second absolute moment of the transformed
amplitude. Hence on a fixed neighbourhood of the support image
\[
   I(u)=T^{-1}\frac{W(z(u))}{|f''(z(u))|}
            \e\big(T\Re f^*(u)\big)+O(T^{-2}).
\]
We extend the amplitude by zero. Outside this neighbourhood,
integration by parts gives $O_j(T^{-j}(1+|u|)^{-j})$.
There are $O(Y^2)$ relevant indices. By \eqref{eq:ab} with the
previous pair, now with scale $Y$ and height $T\ge Y$, the result is
\[
    \ll T^{-1}Y^2(T/Y)^{2\kappa}Y^{2\lambda_0-2}
                    +Y^2 T^{-2}
     = T^{2\lambda_0-1}Z^{2\kappa-2\lambda_0}+Z^{-2}.
\]
This proves the assertion for $B(\kappa,\lambda_0)$.

\subsect{The $A$ operation}
Average the original sum over integral shifts in a square of
side $H$, where $1\le H\le c_2 Z$. Apply Cauchy--Schwarz on the
enlarged support of $O(Z^2)$ lattice points. Each difference
occurs $O(H^2)$ times among the $\asymp H^4$ ordered pairs
of shifts. Thus
\[
  |\Sigma(T,Z)|^2\ll H^{-2}
       + H^{-2}\sum_{0<|h|\le2H}|\Sigma_h|.
\]
For clarity, we normalize a sufficiently high $C^j$ norm of
$W$ to be at most one during this argument.
The sum $\Sigma_h$ has no linear modulation, apart from a
constant of modulus one. Its weight is
$W(z+h/Z)\overline{W(z)}$, its height is $T_h=T|h|/Z$ and
its phase function is
\[
                 f_h(z)=\frac{f(z+h/Z)-f(z)}{|h|/Z}.
\]
On a fixed inner disc, $f_h$ is uniformly close to
$(h/|h|) f_0'(z)$ for small $c_2$ and small initial
perturbation. The exponent is $\mu-1$, including for the
logarithm, and the reference coefficients for all directions
of $h$ lie in a compact subset of $\C^\times$. Prescribe
the inner disc as an outer disc in the induction hypothesis
for these references. Choose the support
disc inside the common new support disc. Then choose $c_2$ and
the initial perturbation small enough for the new tolerance,
using Cauchy's formula on a fixed larger disc inside $D'$.

For $T_h\ge Z$ use \eqref{eq:ab}. For
$c_1 Z\le T_h<Z$, the second bound of \eqref{eq:smallheight}
is at least as strong up to constants, since $2\lambda_0-2\ge-1$.
For $T_h<c_1 Z$, summing the first bound over $h$ costs $O(1)$,
as $T/Z\ge1$. This gives
\[
       |\Sigma(T,Z)|^2\ll H^{-2}+(TH/Z^2)^{2\kappa}Z^{2\lambda_0-2}.
\]
Use an integer $H$ comparable to a small fixed multiple of
\[
                 H_0=\big((T/Z^2)^{-\kappa}
                                Z^{1-\lambda_0}\big)^{1/(1+\kappa)}.
\]
If $H_0$ is bounded the trivial estimate suffices. Otherwise
$H_0\le Z^{1-\lambda_0/(1+\kappa)}$ ensures admissibility.
The result $|\Sigma(T,Z)|\ll H_0^{-1}$ is precisely
\eqref{eq:ab} with the pair $A(\kappa,\lambda_0)$.
All estimates have used only finitely many derivatives of the
weights. Rescaling the initial weight restores the asserted
linear dependence.
\end{proof}

\section{Angular sums and the Hecke functions}\label{sec:angles}

Fix a positive integer $q$ and a character $\omega$ of
$(\OO/(q))^\times$, extended by zero off the units. We allow
$q=1$ with the trivial character. For any integer $k$ with
$\omega(i)i^k=1$ define the Hecke character
\[
          \psi_k((z))=\omega(z)\exp(ik\arg z).
\]
The condition, called admissibility below, makes the expression
independent of the choice of generator. The principal character
occurs when $k=0$ and $\omega$ is principal.

\begin{lem}\label{lem:smooth}
Let $W$ be smooth on a fixed compact subinterval of $(0,\infty)$,
extended smoothly by zero. Write $T=2+|k|+|t|$. For each
$(\kappa,\lambda_0)\in\mathcal P$, $P\ge1$ and $D>0$ we have
\begin{align}
  \frac1P\left|\sum_{\ra} \psi_k(\ra)
               (\NN\ra)^{-it} W(\NN\ra/P)\right|
    &\ll q^2 T^{2\kappa} P^{\lambda_0-\kappa-1}
           +\ind_{k=0}(1+|t|)^{-D}.                              \label{eq:smooth}
\end{align}
All constants here may depend on the pair, $D$, the support and
a fixed finite number of derivatives of $W$.
\end{lem}

\begin{proof}
Sum over generators and divide by four. For $q>\sqrt P$ the
first term suffices by counting. Otherwise fix a residue class
and use the translated lattice with scale $Z=\sqrt P/q$.
On a fixed annulus the phase after removing a constant has
holomorphic part
\[
                     f(z)=\frac{-2t-ik}{2\pi T}\log z .
\]
When $|k|+|t|\ge1$ the coefficient ranges over a compact subset of
$\C^\times$. If $T\ge Z$, cover the annulus by finitely many
discs and apply Lemma~\ref{lem:ab}. Summing the $q^2$ estimates
after division by $P$ costs at most
$T^{2\kappa}P^{\lambda_0-\kappa-1} q^{2+2\kappa-2\lambda_0}$.
If $c_1 Z\le T<Z$, the second estimate of
\eqref{eq:smallheight} suffices. For $T<c_1 Z$ the nonzero dual
frequencies contribute $O_j(Z^{-j})$ after normalization by
nonstationary phase. The zero dual frequency vanishes when
$k\ne0$ by integration over the whole circle. For $k=0$ it
contributes $O_D((1+|t|)^{-D})$ by integration in the norm.
When $|k|+|t|<1$ the second term alone suffices.
\end{proof}

\subsect{A consequence for individual angular characters}
Let $\xi_j((z))=\exp(4ij\arg z)$, $j\ne0$.
Although the proof of Theorem~\ref{th:lines} will use dyadic
sums directly, we give the implication for $L(s,\xi_j)$ to
record the dependence on frequency. For comparison, the
bound of Ricci quoted in \cite[Lemma 7.1]{Stu} has exponent
$1/3$ up to logarithms. J\"arviniemi and Ter\"av\"ainen
\cite[Section 4]{JT} also apply one-dimensional exponent pairs
to sums along lines, with restrictions on directions.

\begin{prop}\label{prop:sub}
For $(\kappa,\lambda_0)\in\mathcal P$ with
$\lambda_0-\kappa>1/2$ one has
\[
           L(1/2+it,\xi_j)
                \ll (2+|j|+|t|)^{\kappa+\lambda_0-1/2}.
\]
In particular $ABA^3 B(0,1)=(11/82,57/82)$ gives $27/82$.
The word $ABAAABAAAB$ gives $179/544$, and
$ABAAABAABABABAABABAAB$ gives $585/1778$.
\end{prop}

\begin{proof}
Put $s=1/2+it$, $T=2+|j|+|t|$. The completion uses
$\pi^{-s-2|j|}\Gamma(s+2|j|)$, as in \cite[(2.1)]{HLR}.
Use the weight
\[
   V_s(x)=\frac{1}{2\pi i}\int_{(2)}
       \frac{\Gamma(s+2|j|+u)}{\Gamma(s+2|j|)}
                      (\pi x)^{-u}e^{u^2}\frac{\dd u}{u}.
\]
Inserting $L(s+u,\xi_j)$ in this integral at $x=1$ and
shifting to $\Re u=-2$ gives the approximate functional equation.
The residue is $L(s,\xi_j)$ and the functional equation on
the new line gives the dual sum with $V_{1-s}$ and a multiplier
of modulus one. In particular both sums have weights satisfying
\[
             x^h V_s^{(h)}(x)\ll_{h,D}(1+x/T)^{-D},\qquad h\ge0.
\]
To see this, shift the weight integral to $-1/4$ if $x\le T$
and to $D+1$ otherwise. On the fixed strip the gamma ratio
is $O_D(T^{\Re u}(1+|\Im u|)^{C_D}\exp(C_D|\Im u|))$
by Stirling's formula, also by integrating the logarithmic
derivative vertically in the right half-plane. The Gaussian
absorbs the height dependence.

Apply Lemma~\ref{lem:smooth} with $q=1$ on a smooth dyadic
partition. The bound at length $P$ is
$O(T^{2\kappa}P^{\lambda_0-\kappa-1/2}(1+P/T)^{-2})$ after
including the square root in the denominator. The sum over $P$
is geometric on either side of $T$, giving the result.
\end{proof}

We will also use
\begin{equation}\label{eq:ak}
    (\kappa,\lambda_0)=A^j B(0,1)
    \quad\Longrightarrow\quad
    \kappa=(2^{j+2}-2)^{-1},\qquad 1+\kappa-\lambda_0=(j+2)\kappa .
\end{equation}
This follows by induction. At any fixed positive power length
it gives some power saving in \eqref{eq:smooth} for $q=1$
when the height is polynomially bounded and $k\ne0$.

\section{Mean squares in angle and height}\label{sec:hybrid}

We need three estimates. The first uses bounded coefficients
and a count of pairs. The second uses arbitrary coefficients
and few frequencies. The third, with no integration in height,
retains only logarithmic losses for divisor weights.

Write
\[
  U(k,t)=\sum_{\NN\ra\asymp P} c(\ra)\psi_k(\ra)(\NN\ra)^{-it}.
\]
Always take admissible $k$ for a fixed finite character.
In a set of pairs $(k,t)$, spacing means $|t-t'|\ge1$
for distinct pairs with the same $k$. We use $\sum^{\rm adm}$
for the admissible indices.

\begin{lem}\label{lem:hybrid}
For $M,T\ge1$ and $|c|\le1$,
\begin{equation}\label{eq:hybrid}
 \sum_{|k|\le M}^{\rm adm}\int_{-T}^T |U(k,t)|^2\,\dd t
                          \ll (MT+P)P\log(2P).
\end{equation}
The same bound holds on a spaced set in the rectangle, and on
translations of the rectangle.
\end{lem}

\begin{proof}
A translation in height is absorbed into $c$. Write $k=k_0+4j$,
choose one generator for each ideal, and absorb the fixed
angular phase and the finite character in the coefficients.
Majorize the interval indicators for $j,t$ by constant multiples
of squared sinc functions at scales comparable to $M,T$.
Their Fourier transforms are bounded by $O(M),O(T)$ with
support of length $O(1/M),O(1/T)$ respectively. Periodize
the first transform. On expanding and taking absolute values
we bound the integral by $O(MT)$ times the number of pairs of
points $z,z'$ of moduli $\asymp R=\sqrt P$ with
\[
  |\arg z'-\arg z|\ll M^{-1},\qquad
                   \big||z'|^2-|z|^2\big|\ll P/T.
\]
We used a unit rotation of $z'$ if needed, allowing bounded
multiplicity. The diagonal contributes $O(P)$ pairs.
For a nonzero difference $h=z'-z$, put
$g=(|\Re h|,|\coord h|)$, $S=\min(M,T)$ and $B=\max(M,T)$.
Then $|h|\ll R/S$. If $M\ge T$ we have
$|\coord(\bar z h)|\ll P/B$. If $T>M$ we have
\[
                    |2\Re(\bar z h)+|h|^2|\ll P/B .
\]
In the latter case the offset $|h|^2$ is kept in the condition
on $z$. In either case we have an interval of length $O(P/B)$
for an integral linear form of content $g$ or $2g$. On each
level the spacing of points is $|h|/g$. At fixed $h$ the number is
\[
                \ll(1+P/(Bg))(1+Rg/|h|).
\]
For $0<|h|\le H_0=C R/S$ the sums of $1$, $1/|h|$ and $g/|h|$
are $O(H_0^2)$, $O(H_0)$ and $O(H_0\log(2+H_0))$ respectively.
For the third sum write $h=g h_0$ with $h_0$ primitive.
The pair count is thus
\[
    \ll P+P/S^2+P^2/(BS^2)+(P/S)\log(2P)+P^2/(BS).
\]
Multiplication by $MT$ proves \eqref{eq:hybrid}.

For a spaced set apply the one-dimensional Sobolev inequality
on intervals of length one centred at the sample points to
$P^{it}U(k,t)$. Its derivative introduces only the bounded
factor $i\log(P/\NN\ra)$. The enlarged height interval and
the constants from the derivative cost a fixed factor.
\end{proof}

For the importance of the coefficient hypothesis, take
$q=1$, $T=1$, $M=P$ and coefficients supported on the ideals
$(l)$ with $l$ a positive integer in $[\sqrt P,\sqrt{2P}]$,
all equal to one. The left side is $\gg P^2$ since on a
small interval about zero the phases lie in a short arc after
a common rotation. A bound by $(MT+P)\sum|c|^2$ times $P^\eps$
would fail. For general mean value estimates see
\cite[Section 5]{Stu} and the discussion there of Coleman's
large sieve. We use \eqref{eq:hybrid} with a loss $X^\eps$
for coefficients bounded by a fixed divisor function times
a fixed power of $\log X$, for $P\le X^{C_0}$. Indeed the
ideal divisor function has the usual subpower bound, by
factorization over rational primes.

\begin{lem}\label{lem:sparse}
Let $c_0>0$ and $C_0>1$ be fixed. For some $\eta>0$ and
$X^{c_0}\le P\le X^{C_0}$ one has
\begin{equation}\label{eq:sparse}
     \sum_{(k,t)\in\cE}|U(k,t)|^2
                      \ll P\sum_{\ra}|c(\ra)|^2
\end{equation}
for every spaced set of at most $X^\eta$ pairs with
$|k|,|t|\le X^{C_0}$ and arbitrary coefficients.
\end{lem}

\begin{proof}
Absorb the fixed character and a representative of the
angular class into $c$ as before. Form the Gram matrix of
the remaining characters with a fixed smooth radial cutoff
equal to one on the support. Its diagonal is $O(P)$.
Each entry uses the difference $(l,u)$ of two frequencies,
with $l$ a multiple of four. By \eqref{eq:smooth} and
\eqref{eq:ak}, choosing $j$ with
$(j+2)c_0>2(C_0+1)$, the entry is
\[
          \ll P X^{-\eta_0}+
                        P\ind_{l=0}(1+|u|)^{-2}
\]
for some $\eta_0>0$. The last term has row sum $O(P)$ by
spacing. Take $\eta<\eta_0$ and apply the row sum bound
and duality.
\end{proof}

\begin{lem}\label{lem:angular}
At each fixed $t$, if $|c(\ra)|\le \tau_j(\ra)$ for fixed $j$,
\begin{equation}\label{eq:angular}
     \sum_{|k|\le M}^{\rm adm}|U(k,t)|^2
                     \ll_j (M+P)P \log^{C_j}(2P).
\end{equation}
\end{lem}

\begin{proof}
Group the terms on one ray after rotation by units.
Distinct primitive directions modulo $\pi/2$ at norms
$\ll P$ are separated by $\gg1/P$ by their integral determinant.
On the ray of a primitive point $z$ there are $O(\sqrt P/|z|)$
multiples. Cauchy--Schwarz on each ray bounds the sum of
the squares of the grouped coefficients by
\[
 \ll\sqrt P\sum_{l\ll\sqrt P}
   \ \sum_{|z|\asymp\sqrt P/l}^{\rm primitive}
                 \frac{\tau_j((lz))^2}{|z|}
         \ll_j P \log^{C_j}(2P).
\]
Indeed $\tau_j((lz))\le\tau_j((l))\tau_j((z))$ and
$\tau_j((l))\le\tau_j(l)^2$. We use
$\sum_{\NN\ra\le x}\tau_j(\ra)^h\ll x\log^{C_{j,h}}(2x)$
for fixed positive integers $j,h$, and the rational integer
analogue. These follow from $\tau_j^h\le\tau_{j^h}$ and
convolution, since there are $O(x)$ ideals of norm at most
$x$. For the divisor inequality, encode $h$ ordered
factorizations of a prime power by aligning the ordered
lists of its prime copies in the $h$ factorizations.
The resulting counts on the $j^h$ possible tuples recover
the $h$ sets of marginals. The usual additive large sieve
\cite{MV,IK} on the separated angles gives \eqref{eq:angular}.
\end{proof}

\section{Individual sums and the principal term}\label{sec:individual}

For the next four sections put $L=\log X$ and let $q\le L^{B_0}$
for a fixed $B_0$. Write $\mathcal L_k(s)=L(s,\psi_k)$ for the
Hecke function including the omission of the primes of $(q)$.
We record the individual estimates to specify the uniformity
in the finite part and to account for the zero frequency.

\begin{lem}\label{lem:individual}
Fix $0<c<C_0$, $D>0$, and $X^c\le P\le X^{C_0}$.
For $|k|,|t|\le X^{C_0}$ and $F=\mug$ or $\vg$, let
\[
  S_{F,P}(k,t)=\sum_{\ra} F(\ra)\psi_k(\ra)
             (\NN\ra/P)^{-it} W(\NN\ra/P).
\]
Here $W$ is a fixed smooth function supported on a compact
subinterval of $(0,\infty)$. Then
\begin{equation}\label{eq:indiv}
    S_{F,P}(k,t)=
      \ind_{F=\vg,\ \psi_k\ {\rm principal}}
                    P\int_0^\infty W(y)y^{-it}\,\dd y
                   +O(P L^{-D}).
\end{equation}
For $F=\mug$ one can also cut the sum at any point within
the interval of norms. The constants can depend on all fixed
parameters.
\end{lem}

\begin{proof}
We recall the zero-free input. Coleman's theorem \cite{Coleman}
in the form of \cite[Theorem 2.5]{KOP}, the classical region
at bounded archimedean parameter \cite[Lemma 2.12]{Mer}
and Siegel's theorem \cite[Lemma 3.1]{KOP} give
\begin{equation}\label{eq:zfr}
    \mathcal L_k(s)\ne0,\qquad
    \Re s\ge1-c_1 L^{-3/4},\quad |\Im s|\le X^{C_0+4}.
\end{equation}
To match the parameters, let $\mathfrak f\mid(q)$ be the
finite conductor of the primitive character. Let $e$ be the
order of the subgroup of units of $\OO$ congruent to one
modulo $\mathfrak f$. Thus $e\in\{1,2,4\}$ and $e\mid k$.
A character of type $e$ modulo $\mathfrak f$ is obtained
by extending the character $u\mapsto u^{-e}$ of the image
of the units to the finite abelian group
$(\OO/\mathfrak f)^\times$. Since every ideal is principal,
the given character is a finite order twist of its
$(k/e)$-th power. The absolute index of the infinite type
in Coleman's theorem is therefore $|k|/e$. Conjugation
allows either sign of the height. The conductor norm is at
most $q^2$, and the archimedean term in the denominator
of the region is $O(L^{2/3}(\log L)^{1/3})$.

For bounded archimedean parameters one may omit the prime
above two and use the unique primary generator of each odd
ideal, congruent to one modulo $(1+i)^3$. On such generators
the angular factor has exponent $k$ and the remaining weight
is a residue class character modulo $\mathfrak f$. This
puts the function among the factors in \cite[Lemma 2.12]{Mer}
with a common modulus dividing $(8q)$. Its usual logarithmic
region suffices here. A possible exceptional zero for
a real character of type zero is separated from one by
$\gg_\nu(q^2)^{-\nu}$ for every $\nu>0$. Choose
$2B_0\nu<1/2$. Removed local factors introduce no zeros
in the region. We understand \eqref{eq:zfr} away from the
pole at one for the principal character.

Set $Z_k=\mathcal L_k$ except that for the principal character
we multiply by $(s-1)/(s+1)$. Put $\eta=L^{-7/8}$ and centre a
disc at $s_0=1+2\eta+iu$ for $|u|\le X^{C_0+3}$. On the disc
of radius $c_1 L^{-3/4}/2$ choose the logarithm of $Z_k$ by
continuation from the Euler product, with the regularizing
factor included. Its real part is $O(L)$ from above by the
polynomial growth given by the functional equation and
convexity on fixed strips \cite[Chapter 5]{IK}. This uses
the archimedean gamma shift $|k|/2$ and polynomially bounded
conductor. The omitted factors are bounded by a fixed power
of $q$ on this strip. On the disc of radius $\eta$ the modulus
of the logarithm is $O(\log L)$ by absolute convergence.
Borel--Carath\'eodory gives $O(L)$ for its modulus on half
the large disc. In Hadamard's three circles theorem, at radius
$4\eta$ the weight of the larger estimate is $O(1/\log L)$.
Thus $|\log Z_k|\ll\log L$ there. It follows by Cauchy's
formula that $Z_k$, $1/Z_k$ and $Z_k'$ have bounds by fixed
powers of $L$ on the required strip from $1-\eta$ to $1+2\eta$.

Apply Mellin inversion to $W$ with the twist in the Dirichlet
series. For $\mug$ the series is $1/\mathcal L_k$,
and for $\vg$ it is $-\mathcal L_k'/\mathcal L_k$.
Shift from $1+2\eta$ to $1-\eta$, crossing only the pole
in the second case for the principal character. Its residue
is the displayed term of \eqref{eq:indiv}. The horizontal
segments at heights $\pm X^{C_0+2}$ and the initial tails
are negligible by repeated integration by parts. The new
vertical integral is $O(P^{1-\eta} L^C)$, which suffices since
$P^{-\eta}\le\exp(-c L^{1/8})$. These arguments allow
cutoffs with fixed-order derivative bounds by fixed powers
of $L$. Smooth a sharp cutoff for $\mug$ at relative scale
$L^{-D-2}$. The change costs $O(P L^{-D-2}+\sqrt P)$ by
counting unit squares in an annulus.
\end{proof}

For a smooth factor with coefficients $1$ or $\log\NN\ra$
and $P\ge X^c$, Lemma~\ref{lem:smooth} and \eqref{eq:ak}
already give $O(P L^{-D})$ in the same frequency range
if $k\ne0$ or $|t|>L^4$. We put $\log\NN\ra$ into the dyadic
weight in the latter application. The term from the dual
origin in \eqref{eq:smooth} must be retained for $k=0$.

\section{A mean over angular and radial frequencies}\label{sec:products}

The point of the mean below is that $M$ can be almost as large
as $X^\beta$ when $T$ is small. This is the regime that occurs
when we return to horizontal lines. A large $T$ allows short
norm intervals. We retain the dependence on their product.

\begin{thm}\label{th:mean}
For $F$, $q$ and $W$ as in Lemma~\ref{lem:individual},
$A,\delta>0$ fixed and $M,T\ge1$ with $MT\le X^{\beta-\delta}$,
\begin{equation}\label{eq:mean}
   \sum_{|k|\le M}^{\rm adm}\int_{-T}^T
           |S_{F,X}(k,t)-R_k(t)|\,\dd t\ll X L^{-A},
\end{equation}
where $R_k(t)$ is the main term of \eqref{eq:indiv} with $P=X$.
\end{thm}

Choose a fixed $b$ with
$\max(0.30,\beta-\delta)<b<\beta$, and put $K=X^b$.
In particular $X>K^{3.24}$. By Lemma~\ref{lem:individual}
we can discard $k=0$, $|t|\le L^5$ in \eqref{eq:mean},
using accuracy $A+7$. For $|t|>L^5$ the integral of $|R_0(t)|$
is negligible by integration by parts. It remains to estimate
$S_{F,X}$ alone on the remaining domain.

\subsect{Products from the convolution identity}
We give the identity to keep track of the lengths of rough
factors. In the convolution algebra of ideals let $\delta_1$
be the unit, $\mathbf{1}$ the constant function,
$h=40$, and
\[
  D_0=(C_1 X)^{1/h},\quad
  m_0=\mug\ind_{\NN\le D_0},\quad
  E=\delta_1-m_0*\mathbf{1}.
\]
Take $C_1$ larger than the upper endpoint of the support of $W$.
Since $E=0$ at norms up to $D_0$, the $h$-fold convolution
$E^{*h}$ vanishes at norms at most $C_1 X$. Expanding
$\mug*(\delta_1-E^{*h})$ gives there
\begin{equation}\label{eq:hb}
   \mug=\sum_{j=1}^h (-1)^{j-1}\binom hj
                 m_0^{*j}*\mathbf{1}^{*(j-1)} .
\end{equation}
For $\vg$ convolve the right side with $\log\NN$.
This is the ideal version of Heath-Brown's identity \cite{HBid}.

Insert smooth dyadic partitions on all variables.
There are at most $80$ variables, and the product of their
lengths is $\asymp X$ in each of $O(L^C)$ boxes. Factors from
$m_0$ retain their sharp truncation and have lengths
$\ll X^{1/40}$. We call the other variables smooth. They have
coefficients $1$ or $\log\NN$ before the dyadic weights.

Separate $W$ by Mellin inversion on the imaginary axis,
writing $s=t-v$ for the shifted height. The integral with
$|v|>X^{\eps_0}$ is negligible by the trivial estimate on
products and rapid decay, where $\eps_0>0$ is fixed small
enough that $M(T+X^{\eps_0})\le K$ for large $X$.
For $|v|\le L^2$ the retained domain has $|s|>L^4$ when $k=0$.
For larger $v$ the additional region $k=0$, $|s|\le L^4$
costs $O(XL^C)$ before integration in $v$, absorbed by rapid
decay beyond $L^2$. No restriction from below on $|s|$ is
needed at $k\ne0$.

\subsect{The product estimate required}
Write $U_P(k,s)$ for an individual factor divided by its
length $P$, or for a group of factors divided by the product
$P$ of their lengths. It suffices to show
\begin{equation}\label{eq:goal}
             \sum_{(k,s)\in\cE}\prod_j |U_{P_j}(k,s)|
                            \ll_D L^{-D}
\end{equation}
for each fixed $D$. Here $\cE$ is any spaced set in
$|k|\le M$, $|s|\le T+X^{\eps_0}$ with $|s|\ge L^4$ when $k=0$.
Indeed, for each $k$ choose a maximum of the product on
each unit interval, intersected with the required closed
domain, then take the even and odd intervals separately.
This bounds the integral by two sums as in \eqref{eq:goal}.

For each group, the coefficients before normalization are
bounded by a fixed divisor function times a fixed power of $L$.
By Lemma~\ref{lem:hybrid},
\begin{equation}\label{eq:meanfactor}
                \sum_{\cE}|U_P|^2\ll_\eps X^\eps(1+K/P).
\end{equation}
On a set of size $\le X^\eta$, for $P\ge X^{c_0}$ with $c_0>0$
fixed and sufficiently small $\eta$ depending on $c_0$,
Lemma~\ref{lem:sparse} gives $\sum_{\cE}|U_P|^2\ll L^C$.
The sum of the squares of the unnormalized coefficients
is $O(P L^C)$ by the divisor estimate in
Lemma~\ref{lem:angular}. For an individual factor of length
$P\ge X^{c_0}$, Section~\ref{sec:individual} gives
\begin{equation}\label{eq:individualfactor}
                         |U_P|\ll_D L^{-D}
\end{equation}
for all $D$, on the specified domain.

For a smooth factor we will use the stronger estimate
\begin{equation}\label{eq:pairfactor}
                 |U_P|\ll L^C K^{2\kappa}P^{\lambda_0-\kappa-1}
\end{equation}
with pairs from $\mathcal P$. Each use of this estimate is
under the following convention. Lemma~\ref{lem:smooth}
allows the additional term
$O_{D'}(\ind_{k=0} L^C(1+|s|)^{-D'})$. When this term is larger
than the first bound, estimate all other factors trivially
by $O(L^C)$ and sum over the spaced $s$ with $|s|\ge L^4$
at $k=0$. Choosing $D'$ large gives any required logarithmic
saving in \eqref{eq:goal}. For all other pairs of frequencies
we retain \eqref{eq:pairfactor}. This removes the error from
the dual origin before any loss of a power of $X$.

\section{The four smooth factors}\label{sec:four}

We prove \eqref{eq:goal}. Fix $0<c_0<10^{-5}$ sufficiently
small that, for some $\eta_1>0$,
\begin{equation}\label{eq:cchoice}
               X^{1-80c_0}\ge K^{1/\beta+2\eta_1}.
\end{equation}
The factors of length below $X^{c_0}$ have small total length
on a logarithmic scale. A factor between this cutoff and
$K^{0.55}$ will be useful if it is small in value, and will
restrict the frequencies if it is large.

\subsect{A factor of intermediate length}
Suppose an individual factor has $X^{c_0}\le P\le K^{0.55}$.
The product $Y$ of the other lengths is
$\gg X K^{-0.55}\gg K^{2.69}$. First take indices where
$|U_P|\le X^{-\gamma}$ with a small fixed $\gamma>0$.
Multiply the other lengths in any fixed order until reaching
$K$. If the complementary product is at least $K$, the sum
of the absolute products of the remaining factors is
$O_\eps(X^\eps)$ by Cauchy--Schwarz and \eqref{eq:meanfactor}.
Otherwise let $P'$ be the length at the crossing,
$A'$ the previous product and $D'$ the complementary product.
Then
\[
  A',D'<K,\qquad P'\ge Y/K^2\gg K^{0.69}.
\]
An empty product has length one.
The crossing factor must be smooth. Use \eqref{eq:pairfactor}
with $(1/6,2/3)$ and \eqref{eq:meanfactor} on the two other groups.
After taking out $X^{-\gamma}$ the cost is
\begin{equation}\label{eq:crossing}
 \ll_\eps X^\eps\frac{K^{1/3}}{\sqrt{P'}}
               \sqrt{\frac{K}{A'}}\sqrt{\frac{K}{D'}}
                = X^\eps\frac{K^{4/3}}{\sqrt Y}.
\end{equation}
Taking $\eps<\gamma/2$ suffices.

On the exceptional indices $|U_P|>X^{-\gamma}$, use
\eqref{eq:meanfactor} on the $l$th power of $U_P$, where
$l=\lceil 1/c_0\rceil$. This is allowed because $l$ is fixed
and the product has length at least $X$. There are
$O_\eps(X^{2l\gamma+\eps})$ such indices. We may thus take
their number $\le X^\eta$ for a fixed sufficiently small $\eta$,
choosing $\gamma$ and then $\eps$ accordingly.
If any length is $\ge K^{1.1}$, the corresponding factor
is smooth. Its bound $O(L^C K^{1/3-0.55})$ suffices by
summation over the exceptional set. Otherwise at least
three lengths are $\ge X^{c_0}$ since
$K^{2.2}X^{80c_0}=o(X)$. Use Cauchy--Schwarz and
Lemma~\ref{lem:sparse} on two of them, and
\eqref{eq:individualfactor} on the third. The logarithmic
saving can be arbitrarily large. This proves \eqref{eq:goal}
in this case.

\subsect{Only smooth factors above the cutoff}
Otherwise all lengths $\ge X^{c_0}$ are $>K^{0.55}$
and belong to smooth factors. Bound the shorter factors
trivially. By \eqref{eq:cchoice} the product $U$ of
the lengths still to be estimated satisfies
\[
                U\ge K^{1/\beta+\eta_1}>K^{3.24}.
\]
In the following bounds a factor $O_\eps(X^\eps)$ is understood.
Each case will save a fixed power before that loss.
On any one of these smooth factors
\eqref{eq:pairfactor} with $A^3 B(0,1)=(1/30,13/15)$
gives
\[
                        K^{1/15}P^{-1/6}\le K^{-1/40}.
\]

If there are at least five factors, make two pairs with
products $>K$ and use \eqref{eq:meanfactor} and Cauchy--Schwarz.
The fifth supplies $K^{-1/40}$. The same argument applies
to four factors when one length is at least $K$, using that
length and one pair as the two groups.

For one or two factors let $P$ be the largest length and
$D'=U/P$. We have $P\ge\sqrt U$. Use the pair $(1/2,1/2)$
on $P$, giving $K/P$. By Cauchy--Schwarz on the remaining
product and \eqref{eq:meanfactor} the cost is $K^{3/2}/P$
if $D'\ge K$ and $K^2/\sqrt{PU}$ otherwise.

For three factors, if two reach $K$ use their mean squares
and the pointwise saving on the third. If only one reaches
$K$, use $(1/6,2/3)$ there and the two mean squares as in
\eqref{eq:crossing}, with cost $K^{4/3}/\sqrt U$.
At least one reaches $K$.

Finally suppose all four are below $K$, in order of lengths
$P_1\le P_2\le P_3\le P_4$. Use \eqref{eq:pairfactor}
on the first two with $\lambda_0-\kappa\ge1/2$ and
\eqref{eq:meanfactor} on the other two. This gives
\begin{equation}\label{eq:fourcost}
   \frac{K^{1+4\kappa}}{\sqrt U}
                     (P_1P_2)^{\lambda_0-\kappa-1/2}
        \le K^{1+4\kappa} U^{-(3/2+\kappa-\lambda_0)/2}.
\end{equation}
The smaller two lengths receive the pointwise bound because
their product is at most $\sqrt U$ and the exponent of that
product is nonnegative.

Here are three choices, obtained by applying the rules in
Section~\ref{sec:process} to $(0,1)$.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Word & $\kappa$ & $\lambda_0$ &
 $(3/2+\kappa-\lambda_0)/(2+8\kappa)$\\
\midrule
$AB$                    & $1/6$ & $2/3$ & $3/10$\\
$ABABABABAAB$           & $13/136$ & $101/136$ & $29/94$\\
$ABABABABABABAABAAAB$   & $1087/11262$ & $4174/5631$ & $344/1115$\\
\bottomrule
\end{tabular}
\end{center}
With the last choice the margin in \eqref{eq:cchoice} gives
a power saving in \eqref{eq:fourcost}. This proves
\eqref{eq:goal} in every box. Integrating the transform of $W$
and summing the boxes now proves Theorem~\ref{th:mean}.

\section{Sectors and periodic tests}\label{sec:sector}

\subsect{From ideal M\"obius to the signs}
For an ideal $(z)$ put $a((z))=f(\NN z)$ with $f=\lambda$ or
$\mu$, optionally setting $a((z))=0$ on nonprimitive generators.
This is well defined since the units preserve the two conditions.
Set
\[
                        \nu=a*\mathbf1,\qquad a=\nu*\mug .
\]
Then $|\nu(\rd)|\le\tau_2(\rd)$ and, for $x\ge2$,
\begin{equation}\label{eq:nu}
              \sum_{\NN\rd\le x}\frac{|\nu(\rd)|}{\sqrt{\NN\rd}}
                                \ll \log^C(2x).
\end{equation}
Indeed, group the Euler factors by rational prime.
The functions are multiplicative between groups, including
with the primitive condition. At every ideal of prime norm
the linear term of $\nu$ vanishes. An inert prime first appears
in degree two. In degree $j\ge2$ the contribution to a local
factor of the majorant is $O((j+1)^2p^{-j/2})$, giving
\eqref{eq:nu} by Mertens' estimate. The grouping matters when
a prime divides both coordinates.

\subsect{Proof of Theorem~\ref{th:sectors}}
First use $F((z))$ with $F=\vg$ or $\mug$. Smooth the
indicators of $I$ and the norm interval at relative scales
$L^{-C}$, $C>A+4$, in angle and logarithmic norm respectively.
The changed region has $O(|I|Y L^{-C}+\sqrt X)$ lattice points
by counting unit squares along its boundary. Each coefficient
is $O(L)$. The angular Fourier coefficients and the Mellin
transform in $\NN z/X$ on the imaginary axis satisfy, respectively,
\[
   \ll_j |I|(1+|k||I|L^{-C})^{-j},\qquad
   \ll_j (Y/X)(1+|t|Y/(X L^C))^{-j}.
\]
Insert a fixed cutoff $W$ equal to one on $[1/2,3]$.
We may truncate at $M=X^{\delta/4}\max(1,1/|I|)$,
$T=X^{\delta/4} X/Y$ using the trivial bound for the sum on
the tails and taking $j$ sufficiently large. Then
$MT\ll X^{\beta-\delta/2}$. The four generators of each ideal
give a factor four at multiples of four and zero otherwise.
Apply Theorem~\ref{th:mean} to the differences with $q=1$.
The cost is $O(|I|Y L^{-A})$. For $\vg$ the constant term
is four times $|I|/(2\pi)$ times the smoothed length in norm.
Replacing $\vg((z))$ by $\Lambda(\NN z)$ costs $O(\sqrt X L^3)$
by the prime power count after Theorem~\ref{th:lines}.

For $a$ use \eqref{eq:nu}. A divisor ideal of norm $d\le 2X$
contributes at most $O(|I|Y/d+\sqrt{X/d})$ points, by rotation
and rescaling. The terms $d>L^D$ therefore cost
$O(|I|Y L^{C_1-D/2}+\sqrt X L^{C_1})$. For $d\le L^D$ use
the result for $\mug$ on the reduced region with a smaller
fixed margin and a larger logarithmic saving. The same proof
applies on $(X-Y,X]$ for $Y\le X/2$. For $Y>X/2$, omit norms
below $XL^{-A-4}$ and split downwards dyadically from $X$.
Omit the last partial interval if shorter than $XL^{-A-4}$.
These omissions are admissible by the same lattice count
and the other intervals retain a fixed margin.
This proves Theorem~\ref{th:sectors}.

\subsect{The periodic estimate used on lines}
From now on $L=\log(2N)$. Let $P_0$ be a function of modulus
at most one on $\OO/(q)$, with $q\le L^{B_0}$. Its average
on the units is denoted by $\langle P_0\rangle^\times$.
For any direction $\theta$ let
\[
        \cW(z)=V(|z|^2/N^2)\,G(\coord(e^{-i\theta}z)/H),
\]
where $V,G$ are smooth with fixed compact supports in
$(0,\infty)$ and $\R$ respectively, and fixed-order derivatives
bounded by fixed powers of $L$. We allow $H\le N$.
All the implied constants below may depend on the indicated
support and derivative bounds.

\begin{prop}\label{prop:period}
For $H\ge N^{\alpha+\delta}$, $\delta>0$, and $F=\vg,\mug$,
\begin{equation}\label{eq:period}
 \sum_{z\ne0} F((z))P_0(z)\cW(z)
     =\ind_{F=\vg}\frac4\pi\langle P_0\rangle^\times
                       \int_\C \cW(z)\,\dd z +O_A(NH L^{-A})
\end{equation}
for each $A>0$.
\end{prop}

\begin{proof}
First suppose the weight is zero off the units. Expand it
there in finite characters with $O(q^2)$ terms of coefficient
at most one in modulus. At normalized radius $r=|z|/N$ let
$c_k(r)$ be the angular Fourier coefficient of $\cW$.
With $K_0=N/H$, for any fixed $j,D\ge0$,
\begin{equation}\label{eq:coeff}
   |(r\partial_r)^j c_k(r)|
          \ll L^{C_{j,D}} K_0^{-1}(1+|k|/K_0)^{-D}.
\end{equation}
Indeed, the angular support has length $O(1/K_0)$,
$K_0\sin(\arg z-\theta)$ is bounded there, and an angular
derivative costs at most $K_0$ times logarithmic factors.
Mellin expansion in $r^2$ introduces further rapid decay
in $t$ by the radial derivative bounds. Insert a fixed norm
cutoff equal to one on the support. Retain
$|k|\le K_0 N^{\eps_0}$, $|t|\le N^{\eps_0}$ for sufficiently
small fixed $\eps_0$ in terms of $\delta$. The tails are
negligible by \eqref{eq:coeff} and trivial estimates.
Summing the units of $\OO$ restricts $k$ to admissible
types for the character considered and gives a factor four.
Theorem~\ref{th:mean} applies with $X=N^2$ since
$K_0 N^{2\eps_0}\le N^{2\beta-\delta+2\eps_0}$.
The coefficient bound gives $O_A(N^2 K_0^{-1} L^{-A})$
after adjusting the precision. The constant term for
$\vg$ gives four times the radial integral in norm of the
angular average, hence $4/\pi$ times the plane integral
with the factor $\langle P_0\rangle^\times$.

For $\vg$, prime ideals dividing $(q)$ and their powers
cost only $O(L^C)$. For $\mug$, separate
$\rd=((z),(q))$ and choose a generator $d$ of $\rd$.
In $z=dy$, the ideal $(y)$ must be coprime to $(q)/\rd$.
For a nonzero contribution it must also be coprime to $\rd$.
Thus it is a unit modulo $(q)$, with coefficient
$\mug(\rd)\mug((y))$. Conversely these conditions give
the required greatest common divisor. Apply the result
on units to $P_0(dy)$ with scales $N/|d|,H/|d|$,
rotating by $\arg d$. The frequency ratio is unchanged,
and the lengths retain a fixed power margin since $|d|\le q$.
There are only logarithmically many terms up to a fixed power.
\end{proof}

\section{Removing small rational frequencies}\label{sec:projection}

We now turn to the line weight. We shall work only with
$H\ge N^{0.32}$ from here to the final sieve application.
Let $|a_m|\le1$ for integers $1\le m\le H$. Fix $T_0=L^{D_0}$
with $D_0$ sufficiently large, to be chosen after the
logarithmic losses in the coefficient estimates.
Divide $[1,H]$ into $V_0=\lceil T_0^6\rceil$ intervals of
comparable length. On each one write
\[
                        a_m=p_m+b_m
\]
where $p_m$ is the orthogonal projection onto the span of
$\e(-am/d)$ for the distinct reduced fractions modulo one
with $d\le T_0$, including zero. Extend the two sequences
by zero elsewhere.

\begin{lem}\label{lem:projection}
The coefficients of each projection in this basis are
$O(1)$. In particular
\begin{equation}\label{eq:bnorm}
       \sum_m |b_m|^2\le H,\qquad
              \|p\|_\infty+\|b\|_\infty\ll T_0^2 .
\end{equation}
For $d\le T_0$ and real $v$,
\begin{equation}\label{eq:cancel}
           \left|\sum_m b_m\e(am/d+vm/H)\right|
                           \ll H |v|/V_0.
\end{equation}
For an integer $g\ge1$ put $H'=H/g$, $b'_j=b_{gj}/g$.
Then $\sum_j|b'_j|^2\le H'$ and \eqref{eq:cancel} holds
for $b',H'$ whenever $gd\le T_0$.
\end{lem}

\begin{proof}
Normalize the inner product on each block by its cardinality.
The Gram matrix has diagonal one. Its other entries are
$O(T_0^2 V_0/H)$ by the spacing of the fractions.
The row sums off the diagonal are $O(T_0^4 V_0/H)=o(1)$.
The inverse has bounded maximum row sum, proving the coefficient
bound. Orthogonality gives the first assertion of \eqref{eq:bnorm}.
In each block subtract the value of $\e(vm/H)$ at an endpoint
and use Cauchy--Schwarz over the full interval.
This gives \eqref{eq:cancel}. The assertion on $b'$ follows
by inserting $g^{-1}\sum_{h\bmod g}\e(hm/g)$ for $g\mid m$
and by the definition of $b'$.
\end{proof}

For the next three sections use a parameter $Q\ge2$ that is
a fixed power of $L$, and assume $H\ge Q^{10}$. We need the
following properties of the residual sequence, allowing absolute
constants in the inequalities:
\begin{align}
  &\sum_m |b_m|^2\le H,\qquad \|b\|_\infty\ll Q^3,
        \qquad b_m=0\quad(m\notin[1,H]),\label{eq:condb}\\
  &|B(a/d+v/H)|\ll H Q^{-3}\quad (d\le Q,\ |v|\le Q^2),
       \qquad B(x)=\sum_m b_m \e(mx).                              \label{eq:conda}
\end{align}
We will use $Q=T_0^{3/4}$, also after extracting a small
content $g$ as in Lemma~\ref{lem:projection}.

\begin{prop}\label{prop:bil}
Let $1\le R\le N$. Take $|\alpha_z|,|\gamma_w|\le1$ supported
on $|z|\asymp\sqrt R$, $|w|\asymp N/\sqrt R$ with $z$ primitive.
Under \eqref{eq:condb}--\eqref{eq:conda},
\begin{equation}\label{eq:bil}
 \left|\sum_{z,w\in\OO}\alpha_z\gamma_w b_{\coord(zw)}\right|^2
   \ll (NH)^2\left(\frac{N}{RH}+ L^{C_2} Q^{-1/32}\right).
\end{equation}
The exponent $C_2$ is absolute, independent of the power of
$L$ defining $Q$.
\end{prop}

We prove the proposition in Sections~\ref{sec:small}
and \ref{sec:multipliers}. For $R$ near $N$ the two factors
have comparable lengths in norm. We will use the fact that
the range in \eqref{eq:bil} reaches this endpoint.

\section{The determinant and the additive estimate}\label{sec:small}

By Cauchy--Schwarz in $w$, the left side of \eqref{eq:bil} is
bounded by a constant times $N^2/R$ times
\begin{equation}\label{eq:open}
  \sum_{w\in\OO} W(w\sqrt R/N)
                 \left|\sum_z\alpha_z b_{\coord(zw)}\right|^2,
\end{equation}
where $W$ is a fixed smooth nonnegative majorant of the
normalized annulus, supported away from zero. On expanding,
write $m_j=\coord(z_j w)$ and $d=|\coord(\overline{z_1}z_2)|$.
If $d=0$ the two primitive vectors are equal or opposite.
The opposite case is excluded by $m_j>0$. For fixed $z$ and
$m$, the solutions for $w$ are spaced by $|z|$ on a line.
The diagonal in \eqref{eq:open} is therefore
\[
          \ll R(1+N/R)\sum_m|b_m|^2\ll NH .
\]

\subsect{The two ordinates}
For $d>0$ the inverse system gives
\begin{equation}\label{eq:inverse}
    |w|=|m_1z_2-m_2z_1|/d,\qquad
                     d\ll D_*:=RH/N\le H .
\end{equation}
Since $z_1$ is primitive, its row in the system
$(\coord z_1,\Re z_1)$ extends to an integral basis.
The second row in this basis has coordinates $(c,\pm d)$,
with $(c,d)=1$ by primitivity of $z_2$. Thus
$z_2\equiv c z_1\bmod d$ and the image in $\Z^2$ of the
system for $w$ is exactly
\begin{equation}\label{eq:congruence}
                        m_2\equiv c m_1\pmod d .
\end{equation}
There are $O(R)$ pairs per $d$, as for each $z_1$ and sign
of the determinant the possible $z_2$ are spaced by $|z_1|$.

\subsect{Small determinants}
First take $d<H/Q^{1/32}$. Insert \eqref{eq:congruence} by
additive characters. Expand $W$ by Fourier inversion in the
plane. For a fixed frequency vector $\xi$ the two sums in
$m_j$ now use frequencies $ch/d$ and $h/d$ up to signs
and shifts from $W$, for $h\bmod d$. Bound the product of
their absolute values by half the sum of their squares.
Multiplication by $c$ permutes the residues. Each shift is
the scalar product of $\xi$ with a column of the inverse
system times $\sqrt R/N$. By \eqref{eq:inverse} the lengths
of these columns after scaling are $\asymp R/(Nd)$.
Integrating the rapidly decreasing majorant of $|\widehat W|$
in the perpendicular direction, we obtain the bound per pair
\begin{equation}\label{eq:kernel}
 \ll \frac1d \sum_{h\bmod d}\int_{\R}
       (1+|v|/t)^{-4}|B(h/d+v/H)|^2\,\frac{\dd v}{t},
                         \qquad t=D_*/d.
\end{equation}
The normalization by $t$ keeps the mass of the kernel bounded
even when the two vectors are nearly parallel.

On a dyadic range $d\asymp F$ replace $t$ by $D_*/F$
at a constant cost. For each reduced denominator $r$ the
weight $\sum_{d\asymp F,\, r\mid d}1/d$ is $O(1/r)$.
At fixed $v$ and $r\asymp J$, the additive large sieve gives
\[
    \sum_{r\asymp J}\frac1r\st_{a\bmod r}
           |B(a/r+v/H)|^2
                       \ll (J+H/J)H,
\]
where the star denotes units. Thus denominators $r>Q$
cost $O(R(F+H/Q)H)$ after summing pairs and integrating.

For $r\le Q$ and $|v|\le Q^2$ use \eqref{eq:conda}.
On $Q^2<|v|\le H$ the normalized kernel is $O(Q^{-2})$.
On a period of length $H$ in $v$, Parseval bounds the
integral of $|B|^2$ by $H^2$. Farther out, on periods with
$|v|\asymp jH$ for positive integers $j$, the kernel is
$O(j^{-4}/H)$ since $t\ll H$. Hence for small denominators
the total on this dyadic range is
\[
           \ll R Q H^2 (Q^{-6}+Q^{-2}+H^{-1}).
\]
Summing the ranges $F\ll H/Q^{1/32}$ gives
$O(R H^2 L Q^{-1/32})$ in \eqref{eq:open}. If we used the
same estimate all the way to $F\asymp H$, the term $RFH$
would be of order $RH^2$.

\section{Counting equal multipliers}\label{sec:multipliers}

It remains to treat $H/Q^{1/32}\le d\ll D_*$.
For each fixed $d$ and $c\bmod d$ as in \eqref{eq:congruence},
the number of ordered pairs $z_1,z_2$ in \eqref{eq:open} is
\begin{equation}\label{eq:bases}
                             O(R/d).
\end{equation}
In fact, write the two vectors as the columns of an integral
matrix. Its two rows are a basis of the lattice
\[
  \cL=\{(u,v)\in\Z^2:v\equiv cu\bmod d\}.
\]
They belong to the lattice and the absolute determinant equals
its index. Both lengths are at most $Y=C\sqrt R$.
If there is such a basis, a shortest nonzero vector, of length
$\ell$, has nonzero determinant with at least one of the rows.
Thus $\ell\ge d/Y$.

For a first row of length $t$, there are $O(1+Y/t)$ possible
completions to a basis since for either orientation they differ
by multiples of this row. Along a shortest vector only two
first rows are possible by primitivity in $\cL$. These contribute
$O(1+Y/\ell)=O(Y^2/d)$. Off this line the number of possible
first rows of length $\le t$ is $O(t^2/d)$ for $\ell\le t\le Y$.
Indeed the parallel lines are spaced by $d/\ell$, and the points
on each by $\ell$. Summing with weight $O(1+Y/t)$ over dyadic
ranges of $t$ proves \eqref{eq:bases}.

\subsect{Two varying frequencies}
Put $a_v(m)=b_m\e(vm/H)$ and
\[
 C_{d,c}(v_1,v_2)
    =\sum_{m_2\equiv c m_1\bmod d}
                   a_{v_1}(m_1)\overline{a_{v_2}(m_2)} .
\]
In the Fourier integral for $W$ the two frequencies satisfy
$|v_j|\ll(D_*/d)|\xi|$. On $|\xi|>Q^{1/32}$ use
\[
       |C_{d,c}|\le (1+H/d)H ,
\]
by Cauchy--Schwarz between residue classes and \eqref{eq:condb}.
There are $O(R)$ pairs per $d$, so the tail contributes
$O_j(RH^2Q^{-j})$ to \eqref{eq:open} for any fixed $j>0$
by rapid decay, using $\log Q\ll Q$. Elsewhere $|v_j|\le V=Q^{1/8}$
for large $Q$. By \eqref{eq:bases} we can bound the remaining
contribution by $O(R)$ times
\begin{equation}\label{eq:supc}
   \sum_{d\ll H}\frac{1}{\vp(d)}
          \st_{c\bmod d}\sup_{|v_1|,|v_2|\le V}
                            |C_{d,c}(v_1,v_2)|.
\end{equation}
We will use orthogonality in $c$. This requires care because
the two frequencies in the supremum can depend on $c$.

\subsect{Reduction to primitive characters}
Split according to $g=(m_1,d)=(m_2,d)$ and write $q=d/g$.
The part with given $g$ is
\[
 \frac1{\vp(q)}\sum_{\chi\bmod q}\chi(c)
        B_g(\chi,v_1)\overline{B_g(\chi,v_2)},\qquad
 B_g(\chi,v)=\sum_{m\le H/g}a_v(gm)\chi(m).
\]
Here and below the trivial character modulo one is primitive.
Split the character sum by conductor $r\mid q$. For a family
$U(\chi^*,v)$ indexed by primitive characters modulo $r$, put
\[
 \cJ_r(U)=\sum_{i=0}^1\int_{-V-1}^{V+1}
              \st_{\chi^*\bmod r}|\partial_v^i U(\chi^*,v)|^4\dd v .
\]
For $B_g$ the argument of this functional is the family evaluated
on the characters modulo $q$ induced by $\chi^*$. We claim that
the average over $c$ of the supremum for the part of conductor
$r$ is
\begin{equation}\label{eq:supj}
              \ll\frac{\sqrt{1+V}}{\vp(q)}\cJ_r(B_g)^{1/2}.
\end{equation}
To see this, first bound the mean by the root mean square.
For any smooth $G$ on the enlarged square we have
\[
 \sup_{[-V,V]^2}|G|^2
       \ll \sum_{i,j=0}^1\int_{[-V-1,V+1]^2}
                              |\partial_1^i\partial_2^j G|^2 ,
\]
by two applications of the Sobolev inequality on a unit interval.
Take the average over $c$ under the integral. The units modulo $d$
map uniformly onto the units modulo $q$, so orthogonality leaves
the sum of products of two squares. The integral of this sum
is $O((1+V)\cJ_r(B_g))$ by Cauchy--Schwarz, as required.

By M\"obius inversion,
\[
 B_g(\chi,v)=\sum_{a\mid q}\mu(a)\chi^*(a)S_{ga}(\chi^*,v),
       \qquad S_h(\chi^*,v)=\sum_{n\le H/h} a_v(hn)\chi^*(n) .
\]
The triangle inequality in fourth norm followed by Cauchy--Schwarz
gives
\[
 \cJ_r(B_g)^{1/2}\le
     \tau(q)\sum_{\substack{a\mid q\\ (a,r)=1}}\cJ_r(S_{ga})^{1/2}.
\]
Write $h=ga$, $q=aru$, $d=hru$ in these terms.
Use $1/\vp(q)\ll L/q\le Lh/d$,
$\tau(q)\le\tau(h)\tau(r)\tau(u)$, and
$\sum_{u\ll H}\tau(u)/u\ll L^2$. There are at most $\tau(h)$
choices of $g,a$ per $h$. Thus \eqref{eq:supc} is
\begin{equation}\label{eq:suph}
 \ll L^3\sqrt{1+V}\sum_{hr\ll H}
          \frac{\tau(h)^2\tau(r)}r\cJ_r(S_h)^{1/2}.
\end{equation}

\subsect{Small products}
For $hr\le Q$ the weight $\ind_{h\mid m}\chi^*(m/h)$, taken
to vanish outside multiples of $h$, has period $hr$.
The sum of absolute values of its normalized Fourier
coefficients is at most $\sqrt r$ by Parseval. Thus
\eqref{eq:conda} gives $|S_h|\ll\sqrt r H Q^{-3}$ for
$|v|\le V+2$. Use a first difference of step $Q^{-3/2}$
and the trivial second derivative bound $O(H)$ to get
$|\partial_v S_h|\ll\sqrt r H Q^{-3/2}$ on the interval
in $\cJ_r$. These terms of \eqref{eq:suph} cost
\[
 \ll L^C(1+V) H^2 Q^{-3}\sum_{hr\le Q}\tau(h)^2\tau(r)\sqrt r
 \ll L^{C'}(1+V)H^2 Q^{-3/2}.
\]

\subsect{Large products}
For $hr>Q$ put $Y=H/h$ and $E_h=\sum_{n\le Y}\tau(n)|b_{hn}|^2$.
For $i=0,1$ the square of $\partial_v^i S_h$ is a character sum
of length $\le Y^2$ whose coefficients have sum of squares
$O(E_h^2)$. At fixed product $n_1n_2$ there are at most
$\tau(n_1n_2)\le\tau(n_1)\tau(n_2)$ terms in the convolution,
and differentiation costs a bounded factor. By the multiplicative
large sieve for primitive characters \cite{IK,MV}, for $r\asymp J$
we have
\[
         \sum_{r\asymp J}\cJ_r(S_h)
                        \ll(1+V)(J^2+Y^2)E_h^2.
\]
We have kept the same interval of integration for every $r$.
Cauchy--Schwarz in $r$ and the mean square bound for $\tau$
give a contribution to \eqref{eq:suph} for these $h,J$ of
\[
      \ll L^C(1+V)\tau(h)^2 E_h(\sqrt J +Y/\sqrt J).
\]
Here $Q/h\ll J\ll H/h$, so the last factor is
$O(\sqrt H+H/\sqrt Q)$. Finally
\[
 \sum_{h\le H}\tau(h)^2 E_h
       \le\sum_{m\le H}\tau(m)^4 |b_m|^2
       \ll H L^{C} Q^{6/64}.
\]
Indeed use H\"older with exponents $64$ and $64/63$, the fixed
divisor moment of order $256$, and both bounds in \eqref{eq:condb}.
This costs only the indicated small power of $Q$. Summing over
the dyadic ranges, the large products contribute
\[
    \ll L^{C'} H^2 (1+V)Q^{6/64}(H^{-1/2}+Q^{-1/2})
                      \ll L^{C'} H^2 Q^{-1/4}.
\]
Together the two product ranges give $O(RH^2 L^{C'}Q^{-1/4})$
in \eqref{eq:open}. Adding the bounds from Section~\ref{sec:small}
and multiplying by $O(N^2/R)$ proves Proposition~\ref{prop:bil}.
All divisor moments used here have fixed order independent of $Q$.

\section{A free factor}\label{sec:linear}

A long variable with a smooth coefficient yields a second
estimate for the remainder. We give details also for the
dependence on the cutoff functions.

\begin{lem}\label{lem:linear}
Suppose \eqref{eq:condb}--\eqref{eq:conda} hold. Take
$1\le R\le NH$, $|\alpha_z|\le1$ supported on primitive
$|z|\asymp\sqrt R$, and smooth $F_1,F_2$ with supports
in fixed compact subsets of $(0,\infty)$. Then
\begin{align}
  &\left|\sum_{z,w}\alpha_z b_{\coord(zw)}
                     F_1(\NN w\,R/N^2) F_2(\NN(zw)/N^2)\right|
    \notag\\
  &\hspace{35mm}\ll NH Q^{-2} + Q^3 L^2 \sqrt{RNH}.
                                                        \label{eq:linear}
\end{align}
The implied constant is bounded by a constant times the
product of the $C^j$ norms of the two weights for some
absolute $j$.
\end{lem}

\begin{proof}
Write $z=a+ib'$, $r=\NN z$. Since $w$ runs over $\OO$,
by a rotation through a unit we can suppose $b'\gg\sqrt R$
at a cost of bounded multiplicity. We have $(b',r)=1$.
Define $t_z$ by $b't_z\equiv a\bmod r$. Then $t_z^2\equiv-1\bmod r$
and
\[
           z\mid n+im\quad\Longleftrightarrow\quad
                                      n\equiv t_z m\bmod r .
\]
We use the large sieve for these roots, as in
\cite[Lemma 2.11]{Mer},
\begin{equation}\label{eq:roots}
 \sum_z\left|\sum_{l\le J}u_l \e(lt_z/r)\right|^2
                         \ll (R+J)\sum_{l\le J}|u_l|^2 .
\end{equation}
Indeed, write $b't_z=a+cr$. Then $t_z/r=c/b'+O(1/R)$,
with $ca\equiv-1\bmod b'$. Thus $c/b'$ is reduced and
each such fraction modulo one occurs $O(1)$ times because
$|a|\ll b'$. Distinct reduced fractions are spaced by
$\gg1/R$. The perturbed fractions can be partitioned into
a bounded number of sets with the same order of spacing,
so \eqref{eq:roots} follows from the additive large sieve.

Apply Poisson summation in $n$ on the residue class above.
For each $z$ the sum over $w$ becomes
\[
    \frac NR\sum_{h\in\Z}\sum_m b_m\e(hm t_z/r)
                   U\left(\frac rR,\frac mH,\frac{hN}R\right).
\]
Here $U(x,y,s)$ is the Fourier transform in $u$ at $s/x$ of
\[
 x^{-1} F_1\big((u^2+(Hy/N)^2)/x\big)
           F_2\big(u^2+(Hy/N)^2\big).
\]
Insert fixed smooth cutoffs in $x,y$ covering the ranges
of interest, with $x$ bounded away from zero. The resulting
weight and any fixed number of derivatives decay rapidly in
$s$, uniformly in $H/N$. For $h=0$ expand in $y$, applying
\eqref{eq:conda} up to frequency $Q^2$ and using decay
and $\sum|b_m|\le H$ beyond. This gives the first term
in \eqref{eq:linear}.

For $h\asymp J_0$ positive, separate $x,y,h/J_0$ by Fourier
inversion with integrated absolute cost
$O_D((1+J_0N/R)^{-D})$ for any fixed $D$. Group $l=hm$
after separation. The coefficients have size $\ll Q^3\tau(l)$
and sum of squares $\ll Q^6 J_0 H\log^3(2J_0H)$. Applying
Cauchy--Schwarz in $z$ and \eqref{eq:roots} gives a cost
\[
 \ll_D \frac{N}{R}\sqrt{R(R+J_0H)J_0H}\,
       Q^3\log^{3/2}(2J_0H)(1+J_0N/R)^{-D}.
\]
Putting $s_0=J_0 N/R$, the factor before $Q^3$ is at
most $\sqrt{RNH}\sqrt{s_0(1+s_0)}$, since $H\le N$.
Sum geometrically on both sides of $s_0=1$, taking for
instance $D=5$. The terms with $h<0$ have the same bound.
Only finitely many derivatives enter these estimates.
\end{proof}

\section{The local factor for primes}\label{sec:constants}

Fix a smooth $V$ supported in a fixed compact subset of
$(0,\infty)$ with fixed-order derivatives bounded by fixed
powers of $L$, and put
\[
             V_*(y)=\int_\R V(u^2+(Hy/N)^2)\dd u.
\]
Let $p_m,b_m$ be the two parts of the projection of
$a_m$ in Section~\ref{sec:projection}. We show that
for $H\ge N^{\alpha+\delta}$ and each fixed $D_0$,
\begin{equation}\label{eq:primeproj}
 \sum_{z\ne0}\vg((z))p_{\coord z} V(\NN z/N^2)
    =N\sum_{m\le H}p_m\sigs(m)V_*(m/H)
                                +O_A(NH L^{-A}).
\end{equation}
We check the normalization before proving this formula.
The separate estimate for $b_m$
will also require control of its correlation with $\sigs(m)$.

\subsect{A local average}
Write $\rho(p)=1+\chi(p)$, $\kappa_p=\chi(p)/(p-\rho(p))$
and $c_p=(1-\rho(p)/p)/((1-1/p)(1-\chi(p)/p))$, with
$\chi=\chi_{-4}$ as in \eqref{eq:series}.
The fraction of $n\bmod p$ for which $n+im$ is a unit
modulo $(p)$ is $1-\rho(p)/p$ if $p\nmid m$ and $1-1/p$
otherwise. Dividing by the fraction of units in $\OO/(p)$
gives
\[
            c_p(1+\kappa_p\ind_{p\mid m}),\qquad
                              c_p(1+\kappa_p/p)=1 .
\]
This holds also for $p=2$.

Put $C_*=\prod_p c_p$. In increasing prime order, by
$L(1,\chi)=\pi/4$ and the prime number theorem modulo four,
\[
   \sigs(m)=\frac4\pi C_*\prod_{p\mid m}(1+\kappa_p)
           =\prod_{p\nmid m}\left(1-\frac{\chi(p)}{p-1}\right).
\]
This is $\psi(m)$ in \cite[(1.4)]{FoI}. In the notation
$\omega(m)=\prod_{p\mid m}(1-\rho(p)/p)^{-1}$ of
\cite[Remark 1.5]{Mer}, we have
$\sigs(m)/\sigs(1)=\varphi(m)\omega(m)/m$. There is a
discrepancy in the absolute normalization in (1.2) of
that reference, also (1.2) in the published version. The
prime product displayed there equals $\sigs(1)$, whereas
$4/\pi$ is the mean over the lines. Indeed, $c_2=1$,
$c_p=1-(p-1)^{-2}$ for $p\equiv1\bmod4$, and
$c_p=1+(p^2-1)^{-1}$ for $p\equiv3\bmod4$. Thus
\[
  C_*\ge\left(\prod_{p\le19}c_p\right)
          \prod_{j\ge19}(1-j^{-2})
       =\frac{5203237039}{4831838208}\,\frac{18}{19}>1.02.
\]
For a numerical study of the variation with $m$ see
Sheelwant \cite{Sheel}.

\subsect{A periodic weight}
Invertibility modulo $(p^j)$
is decided modulo $(p)$. For a periodic $P(m)$ of period
$q$ and modulus $\le1$, we use
$\langle P\rangle^\times$ for the mean of $P(\coord z)$
over the units modulo $(q)$. For any interval
$J\subset[0,H]$,
\begin{equation}\label{eq:local}
   \sum_{\substack{m\in J\\m\ge1}}P(m)\sigs(m)
       = |J|\frac4\pi\langle P\rangle^\times+O(q\sqrt H).
\end{equation}
Indeed, extend $\kappa_p$ multiplicatively to squarefree
integers $d$, putting $\kappa(d)=0$ otherwise. We have
$\sum d^{-1/2}|\kappa(d)|<\infty$. Expand the last product
in \eqref{eq:series} as $\sum_{d\mid m}\kappa(d)$ and sum on
multiples of $d$. For $d\le H$ the error from using the
period mean of $P(dj)$ is $O(q)$ before multiplication by
$\kappa(d)$, and for $d>H$ the tail of the main term is
$O(\sqrt H)$. The Chinese remainder theorem and the local
calculation above evaluate the mean, since the factors
at $p\nmid q$ average to one. Partial summation permits
a further weight at the cost of its supremum and total variation.

Each component of $p_m$ is a bounded multiple of such a $P$
on an interval $J$. Apply Proposition~\ref{prop:period} with
$\theta=0$ and $G$ a smoothing of $\ind_{J/H}$ within
$L^{-B}$ of its endpoints. This changes the discrete sum
by $O((H L^{-B}+1)N L)$ per component and the integral by
$O(NH L^{-B})$, up to the norm of $V$. In the integral,
integrating first over the real coordinate gives
$N V_*(m/H)$ at imaginary coordinate $m$. Use \eqref{eq:local}
to replace integration in $m$ by summation against $P(m)\sigs(m)$.
The errors here total $O(N\sqrt H L^C)$ for some fixed $C$.
Since there are $O(V_0 T_0^2)$ components, taking $B$ and
the precision of \eqref{eq:period} sufficiently large proves
\eqref{eq:primeproj}.

\subsect{The local factor against the remainder}
We have the tail estimate
\[
 \frac1H\sum_{m\le H}
    \left(\sum_{\substack{d\mid m\\d>T}}|\kappa(d)|\right)^2
 \le T^{-1/2}\sum_{d,e}
             \frac{(de)^{1/4}|\kappa(d)\kappa(e)|}{\lcm(d,e)}
 \ll T^{-1/2}
 \qquad(T\ge1).
\]
The two kinds of nonconstant terms at $p$ are $O(p^{-7/4})$
and $O(p^{-5/2})$. In particular $\sum_{m\le H}\sigs(m)^2\ll H$.
For $d\le T_0$, the weight $\ind_{d\mid m}$ lies in the span
of the projection on every block. Replace $V_*$ by a constant
on each block for these terms and apply Cauchy--Schwarz to
the variation and to the tail. This gives
\begin{equation}\label{eq:mainb}
 \left|\sum_{m\le H}b_m\sigs(m)V_*(m/H)\right|
    \ll H \big(\|V_*\|_\infty T_0^{-1/4}
                         +\|V_*'\|_\infty/V_0\big).
\end{equation}

\section{Divisor estimates on a single line}\label{sec:signs}

For the signs we use $a=\nu*\mug$ of Section~\ref{sec:sector}.
We also prepare for one more convolution, needed only in
Theorem~\ref{th:cube}. Fix $\sigma=1/100$ and allow
$|\xi(\ra)|\le1$ supported on $\NN\ra\le N^\sigma$.
Until the proof of that theorem, take $\xi=\delta_1$.

\subsect{Truncating the auxiliary convolution}
In a sum with weight $a_m V(\NN z/N^2)$ as in
Section~\ref{sec:constants}, expand $\xi*a=\xi*\nu*\mug$.
We may truncate $\nu$ to $\NN\rd\le L^{D_1}$ with a total
error $O_A(NH L^{-A})$ if $D_1$ is sufficiently large, before
the projection of $a_m$. Indeed, an ideal of norm $d$ is
a square lattice of mesh $\sqrt d$, hence contains
$O(NH/d+N/\sqrt d+1)$ points in the strip under consideration.
Apply this with the product of the two ideals from $\xi,\nu$,
of norm $O(N^2)$ on the support. Use \eqref{eq:nu} and
\[
        \sum_{\NN\ra\le N^\sigma}\frac1{\NN\ra}\ll L,\qquad
        \sum_{\NN\ra\le N^\sigma}\frac1{\sqrt{\NN\ra}}\ll N^{\sigma/2}.
\]
This gives a bound for the tail of
\[
              O\left(L^C (NH L^{-D_1/2}+N^{1+\sigma/2})\right).
\]
Here $H\ge N^{0.32}$. Write $\nu_1$ for the truncated function.

For $\xi=\delta_1$, $H\ge N^{\alpha+\delta}$, we have
\begin{equation}\label{eq:signproj}
   \sum_{z\ne0}(\nu_1*\mug)((z))p_{\coord z}V(\NN z/N^2)
                                  \ll_A NH L^{-A}.
\end{equation}
For each retained $\rd=(d)$ put $z=dy$, so the scales are
$N/|d|,H/|d|$ and the strip is rotated. Each component of
$p_{\coord z}$ gives a periodic factor in $y$ modulo $(q)$
with $q\le T_0$, times an interval condition.
Use Proposition~\ref{prop:period} with $\mug$ and a smaller
fixed power margin. The smoothing and summation over components
are as in \eqref{eq:primeproj}. The extra total weight of the
$\rd$ is at most a fixed power of $L$, and there is no main term.

\begin{lem}\label{lem:line}
For fixed positive integers $j,k$, fixed $C_0$ and each
integer $1\le m\le N$,
\begin{equation}\label{eq:line}
           \sum_{|n|\le C_0 N}\tau_j((n+im))^k
                                     \ll_{j,k,C_0} N L^{C_{j,k}} .
\end{equation}
\end{lem}

\begin{proof}
The prime ideal factors of norm exceeding $N^{1/8}$ are bounded
in number with multiplicity. Group the remaining prime factors
until the product first exceeds $N^{1/8}$ in norm and repeat.
Keep the final group even if it is smaller. Each group has norm
$\le N^{1/4}$, and their number is bounded. By submultiplicativity
and the largest of the resulting divisor functions,
\[
   \tau_j((n+im))^k\ll_{j,k}
    \sum_{\substack{\rd\mid(n+im)\\\NN\rd\le N^{1/4}}}
                                            \tau_j(\rd)^{C'} .
\]
Write $\rd=(gv)$ with $g$ a positive integer and $v$ primitive.
The condition requires $g\mid m,n$, and then fixes $n/g$
in one class modulo $\NN v$, as in Lemma~\ref{lem:linear}.
The number of possible $n$ is $O(N/(g\NN v))$. Since
$\tau_j((g))\le\tau_j(g)^2$ by prime factorization,
summing separately over $g$ and $(v)$ costs only fixed powers
of $L$ in addition to $N$, by the Euler products of their
harmonic sums.
\end{proof}

\subsect{Two restrictions independent of the projection}
For the residual weight $b_m$, use \eqref{eq:hb} with upper
bound a sufficiently large constant times $N^2$ for the
ideal norm. The arithmetic functions are $\vg$ and
$\xi*\nu_1*\mug$. On a dyadic box the product of lengths is
$\asymp N^2$. The total number of boxes is $O(L^C)$, with
exponent independent of $D_0,D_1$ and the support of $\xi$
within the prescribed range. A sum over ideals can be written
as a sum over generators of each factor. For a fixed product
of $s$ ideals each generator of the product occurs $4^{s-1}$
times, so we divide by that number.

Every coefficient obtained by grouping factors is bounded
by $L^{C_1}$ times a divisor function of fixed order at the
grouped ideal. This follows from $|\nu_1|\le\tau_2$, $|\xi|\le1$
and the bounded number of factors. For a grouping into $z,w$
we can make the following two restrictions at cost
$O_{A'}(NH L^{-A'})$ per box for any fixed $A'$.

\begin{enumerate}
\item Truncate the coefficients of both groups at $L^E$,
except for a single smooth variable left free in
Lemma~\ref{lem:linear}. A discarded coefficient forces
$L^{C_1-E}\tau_j((zw))\ge1$ for some fixed $j$. For each
product $zw=n+im$ the total weight of the factorizations,
apart from $b_m$, is again bounded by a fixed power of $L$
times a divisor function of fixed order. Insert the preceding
majorant and use Cauchy--Schwarz, \eqref{eq:line} and
$\sum_{|n|\ll N,\,m\le H}|b_m|^2\ll NH$.
\item Restrict $g=(\Re z,\coord z)$ to $g\le L^{E'}$.
Otherwise $g\mid n,m$, and $g\le H$. There are
$O(NH L^{-E'})$ points with such a divisor. Apply H\"older
with exponents $2,4,4$ to $b_m$, the divisor majorant and
the indicator of this set. This gains $L^{-E'/4}$ against
fixed logarithmic losses.
\end{enumerate}

It follows that $E,E'$ can be chosen before $D_0$.
In particular, no supremum estimate for $b$ enters
these restrictions. This order of choice will allow $Q$
to absorb all the preceding logarithmic factors.

\section{Proof of the estimate with arbitrary logarithmic saving}
\label{sec:assembly}

We give the last step for the residual sequence in a form
that will also apply with a sieve factor. Put
\[
                        Y_0=(N/H)L^{C_3}.
\]

\begin{lem}\label{lem:group}
Let $H\ge N^{0.32}$. For a given precision $A$, choose
$D_1,E,E'$ as in Section~\ref{sec:signs}. We can take
$D_0$ sufficiently large and then $C_3$ sufficiently large
so that the following holds for $G_1=\vg$ or $\xi*\nu_1*\mug$.
Suppose each contributing box of Section~\ref{sec:signs}
either has a smooth variable from \eqref{eq:hb} or its
von Mangoldt version of length $\ge Y_0$, or admits a partition
into two groups with products of lengths $\gg Y_0$ each.
Then
\begin{equation}\label{eq:resid}
             \sum_{v\ne0} G_1((v))b_{\coord v}V(\NN v/N^2)
                                  \ll_A NH L^{-A}.
\end{equation}
All choices are uniform for the coefficients $\xi$ above.
\end{lem}

\begin{proof}
In the smooth case let $w$ be the free variable and $z$
the product of all others. Then $\NN z\asymp R$ for
$R\ll NH L^{-C_3}$. In the two-group case take for $z$
the shorter product, of length $Y_0\ll R\ll N$,
and use $w$ for the other. In the latter case separate
$V$ by Mellin inversion on the imaginary axis at integrated
cost $O(L^C)$. The twists on both factors preserve the
absolute values of their coefficients.

Apply both restrictions in Section~\ref{sec:signs} with
precision sufficient to sum over boxes. For $g\le L^{E'}$
write $z=gz'$ with $z'$ primitive, and use
\[
 N'=N/g,\qquad H'=H/g,\qquad R'=R/g^2,\qquad b'_j=b_{gj}/g .
\]
On a nonempty box we can adjust $R'$ up to $1$, or
down to $N'$ in the two-group case, if needed, changing
the constants of comparison by bounded factors. With
$D_0>4E'+10$, $Q=T_0^{3/4}$, we have $gQ\le T_0$,
$T_0^2\le Q^3$ and $Q^2/V_0\le Q^{-3}$.
Lemma~\ref{lem:projection} therefore yields
\eqref{eq:condb}--\eqref{eq:conda} on the new scales.
The two estimates used next require only $H'\ge Q^{10}$
as a lower bound for $H'$, which follows from $H\ge N^{0.32}$
and the logarithmic bounds for $g,Q$.

In the smooth case use Lemma~\ref{lem:linear}, putting any
logarithm of $\NN w$ in its weight. The dyadic length of
$w$ is $\asymp (N')^2/R'$. Dividing by $N'H'$ and setting
aside the weights and normalizations, the cost is
\[
                       \ll Q^{-2}+Q^3 L^{2-C_3/2}.
\]
In the two-group case apply Proposition~\ref{prop:bil}.
The corresponding cost is
\[
            \ll\big(g^2 L^{-C_3}+ L^{C_2} Q^{-1/32}\big)^{1/2}.
\]
The term $g^2$ comes from $N'/(R'H')$. Restore a factor
$L^E$ for each truncated group and $g$ for $b_{gj}$.
Since $gN'H'=NH/g$, summing the scales costs at most
a logarithm. All other losses, including the sum over boxes
and the norms of the fixed weights, are bounded by powers
of $L$ independent of $D_0,C_3$. Thus we can first take
$D_0$ sufficiently large for the terms with negative powers
of $Q$, then $C_3$ large enough for both remaining terms.
\end{proof}

\subsect{Application without a sieve}
For $H\ge N^{\alpha+\delta}$, take $\xi=\delta_1$.
If there is no smooth variable of length $\ge Y_0$,
all lengths are $\ll\max(Y_0,N^{1/10})$ since $m_0$
is supported on norms $\ll N^{1/20}$ and $\nu_1$ has
logarithmic length. Form a product in any order until it
first reaches $Y_0$. Its length is
\[
                 \ll Y_0\max(Y_0,N^{1/10})\ll N^2/Y_0
\]
since $\alpha>1/3$. The complementary product has length
$\gg Y_0$, as required by Lemma~\ref{lem:group}.
This use of the lemma only requires a fixed power margin
above $N^{1/3}$.

Combine \eqref{eq:resid}, \eqref{eq:primeproj},
\eqref{eq:mainb}, \eqref{eq:signproj} and the tail estimate
for $\nu$. Take $D_0$ large enough also for \eqref{eq:mainb}.
Testing against every $|a_m|\le1$ gives, by duality,
\begin{equation}\label{eq:radial}
 \sum_{m\le H}\left|
   \sum_{n\in\Z}G_2((n+im)) V((n^2+m^2)/N^2)
               -N M_m V_*(m/H)\right|\ll_A NH L^{-A}
\end{equation}
for $G_2=\vg$, $M_m=\sigs(m)$ and for $G_2=a$, $M_m=0$.

\subsect{The maximum over intervals}
All coefficients here are invariant under conjugation
and the units. We can therefore restrict to $n>0$
in \eqref{eq:radial} by halving the main term and deleting
$n=0$. We describe the argument also for the later use
$G_2=\xi*a$ with $\xi$ invariant under conjugation and
$M_m=0$, once \eqref{eq:radial} has been proved in that case.
All these coefficients have second moment $O(N L^{C_4})$
on each line for $|n|\le4N$, by Lemma~\ref{lem:line} or
the trivial bound for $\vg$. This includes the point $n=0$.

On each line the specified interval corresponds to an
interval in $(n^2+m^2)/N^2$ inside $[1,5]$. Round the endpoints
to a grid of mesh $L^{-C_5}$ and smooth the resulting interval
at that scale, using zero if the rounded interval is empty.
There are $O(L^{2C_5})$ possible smooth tests, with the
required derivative bounds. On the given line the changed
end intervals contain $O(1+N L^{-C_5})$ points because $n\asymp N$
there. By Cauchy--Schwarz their cost, including the possible
deletion at zero, is
\[
              O\left((1+N L^{-C_5})^{1/2} (N L^{C_4})^{1/2}\right)
\]
per line. The error in the positive real integral is
$O(N L^{-C_5}|M_m|)$ and $\sum_{m\le H}|M_m|\ll H$.
Choose $C_5$ sufficiently large for the requested precision
$A$ and then apply \eqref{eq:radial} to all grid tests with
precision $A+2C_5+2$. The sum of the absolute errors for each
test controls its contribution to the sum of the maxima.
The real main term becomes $|I|M_m$. For $\vg$ the prime
power estimate after Theorem~\ref{th:lines} allows the
replacement by either prime weight in that theorem.
This proves Theorem~\ref{th:lines}.

\section{A sieve with an error on each line}\label{sec:sieve}

To prove Theorem~\ref{th:cube} we shall supply the factor
$\xi$ of Section~\ref{sec:signs}. With $\sigma=1/100$ put
\[
        \tau_0=\sigma/8,\qquad
                  Z=L^{B_*}\max(1,N/H^3)
\]
where $B_*$ will be chosen last. If $Z>N^{\tau_0}$ then
$\log L+\plus(N/H^3)\gg_{B_*}\log N$ and the theorem is
trivial with a sufficiently large $C_A$. Otherwise
$H\ge N^{(1-\tau_0)/3}>N^{0.32}$.

\subsect{Products from successive ranges}
Use prime ideals of rational prime norm in the disjoint sets
\[
 \cP_j=\left\{\rp:
    N^{\tau_0/2^{j+1}}<\NN\rp\le N^{\tau_0/2^j},
      \quad \NN\rp\ge Z,\quad \NN\rp\ \text{prime}\right\},
                       \qquad j=0,1,\ldots .
\]
Let $\cD$ consist of squarefree products of these prime
ideals with at most $r_j=2(j+1)$ factors from $\cP_j$.
They have norm at most $N^\sigma$ since $\sum r_j2^{-j}=8$.
Define
\[
                  \xi(\rd)=-\ind_{\rd\in\cD,\ \rd\ne(1)}.
\]
It is invariant under conjugation. Every prime factor used
has norm at least $Z$. We claim that for $1\le m\le N$,
\begin{equation}\label{eq:sieve}
 \sum_{|n|\le4N}\big|a((n+im))-(\xi*a)((n+im))\big|
                                   \ll N\frac{\log Z}{L}.
\end{equation}

First discard the points for which $p^2\mid n^2+m^2$ for a
rational prime under consideration. For $p\nmid m$ there
are two classes modulo $p^2$ since $p$ splits and is odd.
For $p\mid m$ we must have $p\mid n$, and there are $O(L)$
prime divisors of $m$. The discarded set thus has size
$O(NL/Z+N^{\tau_0}+L)$. Cauchy--Schwarz, $|\xi*a|\le\tau_2$
and Lemma~\ref{lem:line} give a cost $O(N L^{-2})$ if $B_*$
is large enough.

Remove from the lists of prime ideals those above $p\mid m$.
They divide none of the remaining points. Let $l_j$ count
the prime ideals on list $j$ dividing $(n+im)$.
For a remaining point, removing any selected divisor $\rd$
changes $a$ by the sign $(-1)^{\Omega(\NN\rd)}$.
Indeed the rational primes in the divisor occur exactly once
in the norm. Primitivity at these primes is automatic and
elsewhere is unchanged. Squarefreeness of the remaining
norm, when required, is likewise equivalent to that of the
original norm. The error at the point is therefore bounded by
\begin{equation}\label{eq:bonf}
           \prod_{j\ge0}\left(\sum_{i=0}^{r_j}(-1)^i
                                      \binom{l_j}{i}\right).
\end{equation}
The negative sign in the definition of $\xi$ includes all
nonempty products with the same coefficient. Each factor of
\eqref{eq:bonf} is nonnegative since $r_j$ is even. Restore
all points in this upper bound, still omitting the primes
over $p\mid m$ from the lists.

For a prime $p$ retained, the two prime ideals give distinct
residue classes of $n$ modulo $p$. A product using both gives
no solutions. Any other product in the expansion gives one
class modulo its norm. Summation over $n$ therefore incurs
$O(N^\sigma)$ error altogether by counting ideals of norm
up to $N^\sigma$. The main term is the length times the
expectation in \eqref{eq:bonf} for independent events of
probability $2/p$ at the retained rational primes.
By Mertens' theorem in progressions modulo four the sum
of probabilities on each list is bounded by an absolute
constant $C$, and the product of the $1-2/p$ on that list
is bounded below. By the Bonferroni inequalities the
expectation of each factor divided by this last product is
$1+O(C^{r_j+1}/(r_j+1)!)$. The product of these losses is
bounded. The omission of the primes dividing $m$ costs
at most $\exp(O(L/Z))$. Thus the full expectation is
\[
       \ll \prod_{\substack{Z\le p\le N^{\tau_0}\\p\equiv1\bmod4}}
                     (1-2/p) \ll \frac{\log Z}{\log N}.
\]
This proves \eqref{eq:sieve}.

\subsect{A choice of side in the bilinear sum}
We prove \eqref{eq:radial} for $G_2=\xi*a$ with $M_m=0$.
Truncate $\nu$ before the projection as in
Section~\ref{sec:signs}. To bound the residual sum
\eqref{eq:resid} use Lemma~\ref{lem:group}. Let $D$ be the
length of the factor from $\xi$, with $Z/2\le D\le N^\sigma$.
Taking $B_*>3C_3+10$ ensures
\begin{equation}\label{eq:move}
                Y_0^3/D\ll N^2 L^{-10},\qquad
                       Y_0^2 D\ll N^{2-\eps_1}
\end{equation}
for an absolute $\eps_1>0$. The second inequality follows
from $Y_0\le N^{(2+\tau_0)/3} L^{C_3}$.

We may suppose no smooth variable reaches $Y_0$.
If $D\ge Y_0$ take the sieve factor alone, leaving a product
of length $\gg N^{2-\sigma}$. If $D<Y_0$, start without
the sieve factor and stop at the first product $P$ of lengths
reaching $Y_0/D$. If the last variable has length
$\ll N^{1/10}$, then $Y_0\le PD\ll Y_0 N^{1/10}$ and we
can adjoin the sieve factor. Otherwise the last variable
is smooth, so $Y_0/D\le P\le Y_0^2/D$.
If $P\ge Y_0$ leave the sieve factor in the complementary
group. The first inequality of \eqref{eq:move} gives that
group length $\gg Y_0$. If $P<Y_0$, adjoin the sieve factor
to $P$. Now $Y_0\le PD<Y_0D$ and the second inequality
of \eqref{eq:move} gives the required complementary length.
This verifies the hypothesis of Lemma~\ref{lem:group}
in all cases. The ability to place the same factor on either
side is what permits $Y_0^3$ to exceed $N^2$.

\section{The periodic estimate at the cubic threshold}
\label{sec:boundary}

It remains to establish the analogue of \eqref{eq:signproj}
with $\xi*\nu_1*\mug$ for the sieve of Section~\ref{sec:sieve}.
The ratio $N/H$ may now exceed the range covered by
Theorem~\ref{th:mean}. We will estimate the sum over $k$
at each Mellin height separately.

\subsect{Large values of the sieve factor}
For $Z/2\le D\le N^\sigma$ let
\[
           B_k=\sum_{\rd}c(\rd)\psi_k(\rd),
\]
where $|c(\rd)|\le1$ and the support is on $\rd\in\cD$
of norm in $[D,2D]$, excluding the unit ideal.
For any fixed $A_1,\eta>0$ we have, for $B_*$ sufficiently
large in terms of these constants,
\begin{equation}\label{eq:few}
 \#\{k\text{ admissible}: |k|\le N,\ |B_k|>D L^{-A_1}\}
                                                    \le N^\eta .
\end{equation}
The assertion is uniform in the coefficients, which may
include a Mellin twist.

Indeed, put $l=\lceil\log N/\log D\rceil$ and $P=(2D)^l$.
Then $N\le P\le N^2$ for large $N$. The coefficients in
$B_k^l$ at $\ra$ are bounded by $l^{\Omega_{\OO}(\ra)}$,
by assigning each prime ideal occurrence to one of the
$l$ positions. Since their norms are at least $Z$, this is
\[
                  \le l^{\log P/\log Z}\le N^{3/B_*}.
\]
Apply Lemma~\ref{lem:angular} with $j=1$ after division by
this bound on each dyadic interval of norms up to $P$.
Cauchy--Schwarz over the intervals gives
\[
             \sum_{|k|\le N}^{\rm adm}|B_k|^{2l}
                        \ll L^C P^2 N^{6/B_*}.
\]
Divide by $(D L^{-A_1})^{2l}$. Since
$l\le 2\log N/(B_*\log L)$ for all sufficiently large $N$,
the ratio is at most $L^C N^{(8+4A_1)/B_*}$ up to an
absolute constant. This proves \eqref{eq:few}.

\subsect{Reduction to a product of two angular sums}
Fix the ideal from $\nu_1$ and extract a generator as in
\eqref{eq:signproj}. For each projected component smooth
its interval and retain its periodic weight on $\OO/(q)$,
$q\le T_0$. To justify the smoothing when the coefficient
is a convolution, use the majorant by a fixed divisor function
and Lemma~\ref{lem:line} on the affected lines. Choose the smooth
transition inside each interval, with width $O(H L^{-B})$
in the original ordinate, so $1\le m\le H$ on the support.
This costs $O(N(1+H L^{-B})L^C)$ per component. Here $B$
can be chosen independently of $B_*$. Empty or shorter
intervals can be omitted at the same cost.

Take $B_*>D_0+2$. Then every ideal from $\xi$ is prime to
$(q)$. In the product of the sieve and M\"obius ideals,
the greatest common divisor with $(q)$ therefore comes
entirely from the latter. Extract that divisor exactly as
in Proposition~\ref{prop:period}. The remaining product is
a unit modulo $(q)$, with the M\"obius coefficient multiplied
by a constant of modulus at most one. Expand the finite
character and angular variables as there.

For clarity, let $X_0$ be the new scale in norm, so
$N^2 L^{-C_6}\ll X_0\ll N^2$ for a fixed $C_6$, and the
angular scale remains $K_0=N/H\le N^{(2+\tau_0)/3}$.
By \eqref{eq:coeff} and Mellin inversion, we can retain
\[
                        |k|\le K=N^{0.68},\qquad |t|\le N^{0.01}
\]
with a power saving on the tails of arbitrary order.
Separate $\xi$ into intervals $[D,2D)$, and for each insert
a fixed smooth norm cutoff $W$ on the M\"obius variable,
at length $U=X_0/D$, equal to one throughout the required
range. Thus
\[
                 U\gg N^{2-\sigma} L^{-C_6}.
\]
Expanding the common weight in the product of the norms
now gives a factor $B_k$ with a twist of height $t$, and
$S_{\mug,U}(k,t)$ as in Lemma~\ref{lem:individual}, up to
factors of modulus one. The Mellin coefficients are
$O(K_0^{-1} L^C(1+|t|)^{-2})$ uniformly in $k$. It suffices
to prove, for each fixed $A_2$,
\begin{equation}\label{eq:lastmean}
 \sum_{|k|\le K}^{\rm adm}|B_k S_{\mug,U}(k,t)|
                              \ll_{A_2} D U L^{-A_2}
\end{equation}
uniformly at each indicated $t$. Indeed $X_0/K_0\le NH$,
and all sums over components, finite characters, small
divisors and dyadic intervals cost at most fixed powers of
$L$ independent of $B_*$.

\subsect{Ordinary and exceptional frequencies}
For $k=0$ use $|B_k|\ll D$ and Lemma~\ref{lem:individual}
directly, including for the principal character.
For $k\ne0$, expand the M\"obius sum by \eqref{eq:hb}
at scale $U$, partition dyadically, and separate $W$ by
Mellin inversion. Its transform can be truncated at $N^{0.01}$
by rapid decay, and the shifted height has modulus at most
$2N^{0.01}$. We work at each fixed shift.
The lengths of the at most $80$ factors have product
$\asymp U$. Normalize each factor by its length.

For $|B_k|\le D L^{-A_1}$ it suffices to obtain an
$O(L^C)$ bound for the sum in $k$ of the absolute normalized
products. As in \eqref{eq:crossing}, stop at the first
product of lengths reaching $K$. If the complementary product
is at least $K$, use Cauchy--Schwarz and
Lemma~\ref{lem:angular} on the two groups. Otherwise the
factor at the crossing has length $P\gg U/K^2$ and is
smooth. Use \eqref{eq:pairfactor} with $(1/6,2/3)$ on
this factor and Lemma~\ref{lem:angular} on the two remaining
groups. The cost is
\[
                \ll L^C K^{4/3}/\sqrt U \ll 1
\]
since $0.68\cdot 8/3<2-\sigma$. At fixed height the angular
bound costs only logarithmic factors for these coefficients.
Thus $A_1$ may be chosen large enough to give the required
precision after summing boxes.

On the exceptional set use $|B_k|\ll D$. By \eqref{eq:few}
it has size at most $N^\eta$, with $\eta<1/20$ chosen small
enough also for Lemma~\ref{lem:sparse} at $X=N$,
$c_0=1/400$ and $C_0=3$. If a length is at least $N^{4/5}$,
the factor is smooth and \eqref{eq:smooth} with $(1/2,1/2)$
gives a normalized bound $O(L^C K N^{-4/5})$. This suffices
even with trivial estimates on all other factors. Otherwise
at least three lengths are $\ge N^{1/400}$ since
$1.6+78/400<2-\sigma$. Apply Lemma~\ref{lem:sparse} and
Cauchy--Schwarz to two of them, using the divisor estimate
in Lemma~\ref{lem:angular} for the coefficients. On the third,
\eqref{eq:individualfactor} gives an arbitrary logarithmic
saving. The other normalized factors are $O(L^C)$.
This proves \eqref{eq:lastmean}.

\subsect{Conclusion}
The precision at each application of the periodic estimate
and the threshold $A_1$ may be chosen after the projection
and the losses in the grid. The choice of $\eta$ is fixed.
Take $B_*$ last to meet all these requirements, including
\eqref{eq:few}, \eqref{eq:move} and the discarded square
factors in \eqref{eq:sieve}. This proves the projected
estimate. Combining it with the residual estimate and the
truncation of $\nu$, we have \eqref{eq:radial} for $\xi*a$.
The maximum argument in Section~\ref{sec:assembly} gives
\[
    \sum_{m\le H}\max_I\left|\sum_{n\in I}
                          (\xi*a)((n+im))\right|\ll_A NH L^{-A}.
\]
Apply \eqref{eq:sieve} once per line, after taking the
maximum. Since $\log Z=B_*\log L+\plus(N/H^3)$, this is
Theorem~\ref{th:cube}.

The sieve error in \eqref{eq:sieve} is uniform even at $m=1$.
For this particular line we lack cancellation in the last
display with the sum over $m$ removed. The main obstacle
in the bilinear argument is then already visible in
\eqref{eq:bil}. The diagonal term $N/(RH)$ cannot be small
at $H=1$ for any $R\le N$.

\section{Division of a norm}\label{sec:quad}

We prove Theorem~\ref{th:quad}. Replacing $t$ by its residue
in $[0,a)$ just translates $j$. For Liouville alone one
can remove $a$ from the denominator by complete multiplicativity.
To treat primes and M\"obius as well, we need to effect
division in the Gaussian integers.

\subsect{The inert primes}
First suppose the theorem has been proved when $a$ is a norm.
Let $d$ be the product of the primes $p\equiv3\bmod4$ that
occur in $a$ to an odd exponent. For $m\in\cM_{a,t}$ each such
$p$ divides both $t$ and $m$. For $0\le r<d$, $a'=ad$ is a norm and
\[
  ad\mid (t+ar)^2+m^2,\qquad
           F_m(dj+r)=d F'_{m,r}(j),
\]
where $F'_{m,r}$ is formed with parameters $ad,t+ar$.
Indeed the valuation of $(t+ar)^2+m^2$ at each $p\mid d$
is even and at least that of $a$. The long coordinate is
unchanged. For $\lambda$ we obtain the constant $\lambda(d)$,
and for $\mu$ the multiplier is
$\mu(d)\ind_{(F'_{m,r}(j),d)=1}$. This too is constant on
each line for fixed $r$, since $d\mid ad,2(t+ar)$.
The original lines form a subset of the admissible lines
for each $r$. Use the result for norms with $2B$ in place of
$B$, summing over $r$ with increased precision. The subtracted
quantity in \eqref{eq:quadsieve} adds up with $d$ copies of
$N/(ad)$. The inequality
$(\sum x_r)_+\le\sum(x_r)_+$ justifies this summation.

For $d>1$ a prime divisor of $d$ divides every value on
each admissible line, and \eqref{eq:seriesq} vanishes.
The prime powers of exponent at least two in the full problem
cost $O(N L^C)$ altogether. There are $O(NL)$ such powers
$p^j\ll N^2$, and the number of representations of $ap^j$
as $n^2+m^2$ is at most $4\tau(a)(j+1)$. Values equal to a
prime divisor of $d$ itself are impossible for large $N$.
This proves the reduction.

\subsect{Choosing a Gaussian divisor}
Suppose $a$ is a norm. For every $m\in\cM_{a,t}$ we may choose
$s\in\OO$ of norm $a$ with $s\mid t+im$. At split primes allocate
the exponent in $a$ between the two available valuations
of $t+im$. At $2$ there is one prime ideal of norm $2$,
and at inert primes take half the exponent in $a$.
These choices are possible because $a\mid\NN(t+im)$.

For each of the $O(L^C)$ candidates $s$ it suffices to prove
the estimates on all lines with $s\mid t+im$. This covers
any assignment of the lines to candidates. The problem for
fixed $s$ is precisely
\begin{equation}\label{eq:latticeq}
             sz=n+im,\qquad n\equiv t\bmod a,\qquad
                           \NN z=F_m((n-t)/a).
\end{equation}
Indeed $s\mid a$ in $\OO$. In particular lines outside the
specified set make zero contribution to the arithmetic sum.
We test the sums on $1\le m\le H$ against arbitrary $|a_m|\le1$
and change the cutoff to $V(n/N)$ with smooth $V$ supported
in $[1/2,3]$. There is no halving of an integral here.
We may insert a smooth cutoff in $\NN(sz)/N^2$ equal to one
on $[1/4,10]$.

\subsect{The local factor after division}
Let $S_s(m)$ be $\sigs_{a,t}(m)$ on $s\mid t+im$ and zero
elsewhere. For $p\nmid a$ we have $\rho_m(p)=1+\chi(p)$
if $p\nmid m$ and $\rho_m(p)=1$ otherwise. For $p\mid a$
the polynomial becomes linear or constant modulo $p$.
Thus $\rho_m(p)=1$ if $p\nmid 2t$, and otherwise it is
$p$ or zero according as $p$ does or does not divide
$(t^2+m^2)/a$. In particular the weight
\[
    J_s(m)=\ind_{s\mid t+im}\prod_{p\mid a}
              \frac{1-\rho_m(p)/p}{(1-1/p)(1-\chi(p)/p)}
\]
extended by zero has period dividing $a^2$ and norm $O(L^{C(B)})$.
For any $P(m)$ of period $q$ and modulus $\le1$ and
$J\subset[0,H]$ an interval we have
\begin{align}
  \sum_{\substack{m\in J\\m\ge1}}S_s(m)P(m)
   &= |J|\frac4\pi\,\EE_{z\bmod(aq)}^\times
                  P(\coord(sz))\ind_{\Re(sz)\equiv t\bmod a}
                           +O\big(q L^{C(B)}\sqrt H\big).
                                                    \label{eq:avgq}
\end{align}
Here the expectation is on the units. To compute it, initially
average over all $z$ with $sz$ in a large square and insert
the indicator of being a unit modulo $(aq)$. The number of
points before restriction is asymptotic to the area divided
by $a$. Write $n=aj+t$. The factor $1/a$ in the length
of the range of $j$ cancels this normalization, leaving
the restriction $s\mid t+im$. For each such $m$ the proportion
of $j$ giving units is $\prod_{p\mid aq}(1-\rho_m(p)/p)$,
by \eqref{eq:latticeq} and the Chinese remainder theorem.
Divide by the proportion of units
$\prod_{p\mid aq}(1-1/p)(1-\chi(p)/p)$.
At $p\nmid aq$ the factors of \eqref{eq:seriesq} average to
one independently of the finite conditions. To justify this
last assertion and the error on a finite interval, expand
as in \eqref{eq:local} over $(d,a)=1$ with periodic function
$J_s P$ of period dividing $a^2q$. For the estimate against
$b_m$ in \eqref{eq:mainb} use the same expansion and retain
$d\le T_0/a^2$. The period of $J_s(m)\ind_{d\mid m}$ is
then $\le T_0$. The normalized root mean square of the tail
is $O(L^{C(B)}(T_0/a^2)^{-1/4})$, sufficient with $D_0$
chosen after $B$.

\subsect{The two residual estimates}
In a box of \eqref{eq:hb} with the auxiliary factors as needed
the product of lengths is now $\asymp N^2/a$. The truncation
of $\nu$ before projection is still valid by the lattice
estimate of Section~\ref{sec:signs} at the reduced scales.
The two restrictions there use \eqref{eq:line}, which still
suffices since every ideal divisor of $(z)$ divides $(n+im)$.
We spell out the two changes in grouping.

In the two-group case keep the shorter group and multiply
the longer by $s$. This is an injection with the same bound on
the coefficients. The shorter length is $\ll N/\sqrt a\ll N$,
and the product of lengths after multiplication is $\asymp N^2$.
Extract the integer content of the shorter group as before,
since it divides $n,m$. Separate the real congruence by the
residues of both factors modulo $(a)$, at cost $O(a^4)$.
After the extraction the congruence is on $g$ times the product,
so this separation works also if $(g,a)>1$. Fourier expansion
in angle and Mellin inversion in norm separate $V(n/N)$
with its radial cutoff at integrated cost $O(L^C)$,
by smoothness on a fixed annulus. Use Proposition~\ref{prop:bil}
as in Lemma~\ref{lem:group}.

If a smooth variable reaches $Y_0$, use it for $w$ and
multiply the other group by $s$ before extracting its content.
The length of the resulting group is $\ll NH L^{-C_3}$.
Expand the long-coordinate congruence by additive characters.
Writing $N,H,R$ for the reduced parameters and $y$ for
the primitive factor, it remains to adapt Lemma~\ref{lem:linear} to
the weight $\e(cn/a)V(n/N)$ with $n+im=yw$.
Here $c$ is integral, including the content in the character.
In the notation $r=\NN y$, $n\equiv t_y m\bmod r$, take
$0\le t_y<r$. In Poisson summation use
\[
 j=ah-cr,\qquad \frac hr-\frac ca=\frac{j}{ar},\qquad
                   \frac{h t_y}{r}=\frac{j t_y}{ar}+\frac{c t_y}a.
\]
The transform now decays in $jN/(aR)$, with the same derivative
bounds since the additional weight in the integral is $V(u)$.
For $j=0$ the frequency in $m$ has denominator dividing
$a\le Q$, so \eqref{eq:conda} applies. For $j\ne0$ group
the $y$ by $cr$ and $c t_y$ modulo $a$. The restriction on $j$
and the additive shift $c t_y/a$ are fixed within each group.
The points $t_y/(ar)$ lie in a bounded number of sets of
spacing $\gg1/(aR)$, by the proof of \eqref{eq:roots}.
Thus for $|j|\asymp J_0$ the cost per group is
\[
 \ll L^C\frac NR \sqrt{R(aR+J_0H)J_0H}\, Q^3\log^{3/2}(2J_0H)
                                  (1+J_0N/(aR))^{-5}.
\]
Putting $s_0=J_0N/(aR)$, the part after $L^C$ and before
$Q^3$ is at most $a\sqrt{RNH}\sqrt{s_0(1+s_0)}$.
Hence all additional losses are bounded by fixed powers of
$L$ chosen before $D_0$ and $C_3$.

The grouping tests of Sections~\ref{sec:assembly}
and~\ref{sec:sieve} work with $N^2/a$ for the original
product. For the former the margin is a fixed power of $N$.
For the latter take $B_*>3C_3+B+10$ to ensure
$Y_0^3/D\ll (N^2/a)L^{-10}$ in \eqref{eq:move}.
The second inequality there retains a power margin.

\subsect{The projection and the sieve}
Each projected component now has periodic weight
$P(\coord(sz))\ind_{\Re(sz)\equiv t\bmod a}$ on $\OO/(aq)$.
The direction has rotated and the scales are
$N/\sqrt a,H/\sqrt a$. The ratio of scales is unchanged.
The bound \eqref{eq:coeff} holds with $V(n/N)$ and the
radial cutoff since their derivatives in normalized polar
coordinates cost only fixed powers of $L$. In
Proposition~\ref{prop:period} we have a smaller fixed power
margin, and in Section~\ref{sec:boundary} the norm length
$X_0$ changes by at most another power of $L$. Take $B_*$
larger also than the exponent in the complete finite modulus.
Thus the projected estimates apply unchanged apart from
the local density. Area in $z$ is area in $n,m$ divided
by $a$. By \eqref{eq:avgq} the main term on line $m$ for
the smooth test is
\[
                        \frac Na S_s(m)\int_\R V(u)\dd u .
\]

For \eqref{eq:sieve} use $|aj+t|\le4N$. Every prime
on the lists exceeds $a$ for large $N$. The residue classes
modulo $p,p^2$ therefore transfer bijectively to $j$,
and divisibility by each prime ideal on a list is the
same for $z$ and $sz$. The counting errors are unchanged,
and the main term in the upper bound is now
$O((N/a)(\log Z)/L)$. Increase $B_*$ to make the cost of
discarding squares $O(N/(a L^2))$ by \eqref{eq:line}.
Finally apply the grid directly in $n/N$ as in
Section~\ref{sec:assembly}, using $\sum_{m\le H}|S_s(m)|
\ll H L^{C(B)}$ from the divisor expansion. Sum over $s$
with increased precision, charging the sieve error once
on each assigned line. This proves Theorem~\ref{th:quad}.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance in developing
the arguments, writing the manuscript, checking the references
and conducting internal reviews. The arguments are proposed proofs.
No part is claimed to have been verified and understood by a human.
The results have not been formally verified in Lean.

\end{document}